\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Complete surfaces in hyperbolic space with prescribed third fundamental form and a circle or a point at infinity},pdfauthor={Tejasvi Singh Tomar}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\dS}{\mathrm{dS}}
\newcommand{\I}{\mathrm{I}}
\newcommand{\II}{\mathrm{I\!I}}
\newcommand{\III}{\mathrm{I\!I\!I}}
\newcommand{\eps}{\varepsilon}
\newcommand{\bC}{\mathbf{C}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cQ}{\mathcal{Q}}

\newcommand{\Cr}{\mathcal{C}_h(r)}
\newcommand{\cen}{\mathsf{c}}
\newcommand{\kmax}{\kappa_{\max}}
\newcommand{\kmin}{\kappa_{\min}}
\newcommand{\Hhat}{\hat{H}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\dvg}{div}
\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\arcosh}{arcosh}
\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\area}{area}

\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\inte}{int}

\DeclareMathOperator{\sat}{sat}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\SO}{SO}
\title[Prescribed third fundamental form]{Complete surfaces in hyperbolic space with prescribed third fundamental form and a circle or a point at infinity}
\author{Tejasvi Singh Tomar}
\date{}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
Schlenker asked whether a complete metric of curvature less than $1$ on the disc, with closed geodesics longer than $2\pi$, is the third fundamental form of a unique embedded surface in hyperbolic $3$-space whose ideal boundary is a round circle, and asked the same for metrics conformal to the plane and surfaces with one ideal point. We prove existence and uniqueness in the first case if the logarithm of the conformal factor relative to the hyperbolic metric is bounded with all its derivatives and, for some $\varepsilon>0$, the curvature is at most $1-\varepsilon$ and simple closed geodesics have length at least $2\pi+\varepsilon$. In the second we prove existence under the same conditions relative to the Euclidean metric, and uniqueness if moreover the curvature is $O(|z|^{-2})$. Uniqueness is for the embedding as a map, up to ambient isometries. In this sense the literal questions have a negative answer: for each we give a metric satisfying the hypotheses for which no realization is unique. Whether these metrics have realizations, and uniqueness of the surface in general, remain open.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

Let $f$ be an immersion of a surface in hyperbolic space $\HH^3$ with shape operator $B$. Its third fundamental form is $\III=\I(B\cdot,B\cdot)$, where $\I$ is the induced metric. If the surface is strictly convex, $\III$ is a Riemannian metric, namely the metric induced on the dual surface in de Sitter space, and its curvature $K_{\III}=1-1/\det B$ is less than $1$. The problem of prescribing $\III$ is well understood for compact convex polyhedra~\cite{HR93}, for surfaces invariant under Fuchsian groups~\cite{LS00} and for the boundaries of convex co-compact manifolds~\cite{Sch06}: the conditions are that the curvature is less than $1$ and that the contractible closed geodesics are longer than $2\pi$, and the realization is unique. This paper concerns complete surfaces without any group.

\subsection{The questions}
In a survey of the Weyl problem for complete surfaces~\cite{Schlenker20}, Schlenker asks:

\begin{quote}
\emph{Question 4.10.} Let $h$ be a complete conformal metric on the disk $D$, with curvature $K<1$ and closed geodesics of length $L>2\pi$. Is there a unique embedding of $(D,h)$ in $H^3$ with third fundamental form $h$ such that the ideal boundary of the image is a round circle?

\emph{Question 4.12.} Let $h$ be a complete hyperbolic metric on the disk $D$, with curvature $K<1$ and closed geodesics of length $L>2\pi$. Assume that $(D,h)$ is conformal to $\C$. Is there a unique embedding of $(D,h)$ in $H^3$ with third fundamental form $h$ such that the ideal boundary of the image is a point?
\end{quote}

A metric of constant negative curvature on the disc is conformal to the disc, so we read the second question for complete Riemannian metrics of conformal type $\C$. In both questions uniqueness is understood up to isometries of $\HH^3$~\cite[p.~5]{Schlenker20}. It is also said there that the questions are asked in a general form, and that stronger hypotheses may be needed~\cite[p.~4]{Schlenker20}. We prove positive answers under bounds on the curvature and on the logarithm of the conformal factor of $h$. What can fail without such bounds is stated in Theorem~\ref{thm:negative}.

We fix the terminology. Let $M$ be the open unit disc $\D$ or the plane $\C$, and let $h$ be a $C^\infty$ metric on $M$. A \emph{realization} of $h$ is a $C^\infty$ embedding $f\colon M\to\HH^3$ with $f^*\III=h$ such that $f(M)$ is strictly convex ($\II>0$) and is the boundary of a closed convex set $\Omega$ with nonempty interior. The ideal boundary $\partial_\infty f(M)$ is the set of accumulation points of $f(M)$ in the sphere at infinity. We call $f$ a \emph{circle realization} if $\partial_\infty f(M)$ is a round circle, and a \emph{point realization} if it is a single point. Two realizations $f_1,f_2$ of $h$ are \emph{congruent} if $f_1=g\circ f_2$ for an isometry $g$ of $\HH^3$. Thus uniqueness up to congruence is uniqueness of the map. It is equivalent to the statement that every isometry between the third fundamental forms of two such surfaces is the restriction of an isometry of $\HH^3$, and it is stronger than uniqueness of the surface $f(M)$ up to isometries of $\HH^3$.

\subsection{A round circle at infinity}
Let $h_0=4|dz|^2/(1-|z|^2)^2$ be the Poincar\'e metric of $\D$. A conformal metric $h=e^{2u}h_0$ on $\D$ has \emph{bounded derivatives}~\cite[Definition~1.10]{Schlenker20} if for every $k\ge0$ the covariant derivative $\nabla^ku$ with respect to $h_0$ is bounded; here $\nabla^0u=u$. Such a metric is complete, and its curvature is bounded.

\begin{theorem}\label{thm:circle}
Let $h$ be a conformal metric on $\D$ with bounded derivatives. Assume that for some $\eps>0$ the curvature satisfies $K_h\le1-\eps$ and every simple closed geodesic of $h$ has length at least $2\pi+\eps$. Then $h$ has a circle realization, and any two circle realizations of $h$ are congruent.

Moreover, if $f$ is a circle realization of $h$ and $\Omega$ is the convex set bounded by $f(\D)$, then $\partial_\infty\Omega$ is a closed round disc, the induced metric of $f(\D)$ is complete, and $f(\D)$ lies within bounded distance of the plane bounded by its ideal circle.
\end{theorem}

If $K_h\le0$, then $(\D,h)$ has no closed geodesics by the Cartan--Hadamard theorem. This gives the following case, in which the hypotheses are easy to check.

\begin{corollary}\label{cor:nonpos}
Let $h$ be a conformal metric on $\D$ with bounded derivatives and $K_h\le0$. Then $h$ has a circle realization, and any two circle realizations of $h$ are congruent.
\end{corollary}

The proof of Theorem~\ref{thm:circle} rests on bounds that are uniform in $h$. For a sequence $\bC=(C_k)_{k\ge0}$ of positive numbers and $\eps\in(0,\frac12]$, let $\cG_\D(\bC,\eps)$ be the set of metrics $h=e^{2u}h_0$ on $\D$ with $|\nabla^ku|\le C_k$ for all $k\ge0$, $K_h\le1-\eps$, and all simple closed geodesics of length at least $2\pi+\eps$.

\begin{theorem}\label{thm:bounds}
For every $\bC$ and every $\eps\in(0,\frac12]$ there are constants $0<k_0\le k_1<\infty$, $b<\infty$ and $c_m<\infty$ $(m\ge1)$, depending only on $\bC$ and $\eps$, such that every circle realization $f$ of every $h\in\cG_\D(\bC,\eps)$ has the following properties. Its principal curvatures lie in $[k_0,k_1]$; the covariant derivatives with respect to $h$ of the inverse of its shape operator $B$ satisfy $|\nabla^m(B^{-1})|_h\le c_m$; and $f(\D)$ lies within distance $b$ of the plane bounded by its ideal circle.
\end{theorem}

An upper bound for the principal curvatures under these hypotheses is stated in~\cite[Lemma~3.1(2)]{Schlenker20}, with a sketch of a proof, for convex sets whose boundary is a disjoint union of discs. We give a proof for one disc.

\subsection{One point at infinity}
For a conformal metric $h=e^{2u}|dz|^2$ on $\C$, derivatives of $u$ are taken with respect to the Euclidean metric. Let $\cG_\C(\bC,\eps)$ be the set of metrics $h=e^{2u}|dz|^2$ on $\C$ with $|\nabla^ku|\le C_k$ for all $k\ge0$, $K_h\le1-\eps$, and all simple closed geodesics of length at least $2\pi+\eps$.

\begin{theorem}\label{thm:point}
Let $h\in\cG_\C(\bC,\eps)$ with $\eps\in(0,\frac12]$. Then $h$ has a point realization. In the upper half-space model with ideal point $\infty$, the image of every point realization of $h$ is the graph of a positive function over the whole horizontal plane. The principal curvatures of every point realization of $h$ lie in $[k_0,k_1]$ and $|\nabla^m(B^{-1})|_h\le c_m$ for $m\ge1$, where $0<k_0\le k_1<\infty$ and $c_m<\infty$ depend only on $\bC$ and $\eps$.
\end{theorem}

We prove uniqueness if the curvature decays quadratically.

\begin{theorem}\label{thm:decay}
Let $h=e^{2u}|dz|^2$ be a metric on $\C$ such that $\nabla^ku$ is bounded for every $k\ge0$, $K_h<1$, every closed geodesic of $h$ is longer than $2\pi$, and
\begin{equation}\label{eq:Q}
|K_h(z)|\le C_K(1+|z|)^{-2}\qquad\text{for all }z\in\C .
\end{equation}
Then $h$ has a point realization, and any two point realizations of $h$ are congruent.
\end{theorem}

Among the metrics with $K_h<1$ and closed geodesics longer than $2\pi$, Theorem~\ref{thm:decay} applies in particular to those for which $u$ is bounded and $h$ is flat outside a compact set: then $u$ is harmonic there, and interior estimates show that all its derivatives are bounded. If all derivatives $\nabla^ku$, $k\ge0$, are bounded, it applies when $|K_h|\le C(1+|z|)^{-2-\delta}$ with $\delta>0$. It also applies to some metrics for which $K_h$ is not integrable and $u$ has no limit at infinity (Example~\ref{ex:log}). We obtain the asymptotic behaviour of the surface as well: if $r(z)$ is the logarithm of the Euclidean radius of the hemisphere tangent to the surface at $f(z)$, then $r+u$ converges to a constant at infinity, at a rate $O(|z|^{-\eta})$ for every $\eta<4/5$ (Proposition~\ref{prop:expansion}).

\subsection{Without bounds}\label{sec:without}
The hypotheses of the two questions contain neither a lower bound for the curvature nor a bound for the conformal factor at infinity. This matters, as the following theorem shows.

\begin{theorem}\label{thm:negative}
\begin{enumerate}[label=(\alph*)]
\item There is a complete metric $h_*$ on $\D$, conformal to the disc, with $K_{h_*}\le\frac14$ and without closed geodesics, such that no circle realization of $h_*$ is unique up to congruence.
\item There is a complete metric $h_{\C}$ on the plane, conformal to $\C$, with bounded curvature $K_{h_\C}\le\frac14$ and all closed geodesics of length at least $3\pi$, such that no point realization of $h_\C$ is unique up to congruence.
\end{enumerate}
More precisely, in both cases either the metric has no such realization, or every such realization belongs to a one-parameter family of pairwise non-congruent realizations with the same image.
\end{theorem}

So the literal questions, for embeddings up to isometries of $\HH^3$, have a negative answer. For $h_*$ and $h_\C$ we do not know whether a realization exists; if one does, all realizations in the family have the same image, so uniqueness of the surface is not refuted.

The mechanism is simple. Both metrics have a one-parameter group of isometries. If a realization were unique as a map, it would be equivariant, and the image would be invariant under a one-parameter group of isometries of $\HH^3$. For $h_*$ and $h_\C$ a computation excludes such surfaces. The metric $h_\C$ is rotationally symmetric with a cylindrical end whose parallels have length tending to $\pi<2\pi$. No closed geodesic is short, but in the coordinate of $\C$ the logarithm $u$ of the conformal factor tends to $-\infty$ at infinity, so $h_\C$ is not in any class $\cG_\C(\bC,\eps)$. On the other hand, the curvature of $h_\C$ is bounded with all its derivatives and its injectivity radius is bounded below. Thus bounds of this kind, added to the hypotheses of Question~4.12, do not imply that there is exactly one point realization up to congruence. The curvature of $h_*$ is not bounded below.

\subsection{Relation to earlier work}
\emph{A circle at infinity.} In~\cite{TomQ} Question~4.10 is answered affirmatively, without bounds on derivatives, for complete metrics with $-1/\eps\le K_h\le-\delta<0$~\cite[Theorem~12]{TomQ}, and for metrics that are complete and conformal to the disc, with $-1/\eps\le K_h<1$, that satisfy $K_h\le-\delta<0$ outside a compact set and have a convex pole~\cite[Theorem~13]{TomQ}. The uniqueness statement in Corollary~\ref{cor:nonpos} is~\cite[Theorem~14.53]{TomQ}, and uniqueness in Theorem~\ref{thm:circle} is deduced in the last section of~\cite{TomQ} from the bound of~\cite[Lemma~3.1(2)]{Schlenker20}. New here are the existence statements, which were open even for $K_h\le0$ if $K_h$ is not bounded above by a negative constant outside a compact set, and the proof of the uniform bounds; for $K_h\le0$ bounds for a single realization are in~\cite[Theorem~14.53]{TomQ}. We use~\cite{TomQ} throughout, and we quote its results with the numbering of its version~4.

For metrics of constant curvature, surfaces whose boundary at infinity is a union of circles were studied by Schlenker, who proved existence and uniqueness for a prescribed complete third fundamental form of constant negative curvature, with ends of infinite area and closed geodesics longer than $2\pi$, on a punctured sphere~\cite[Th\'eor\`eme~B]{Schlenker98aif}, and surfaces with a given Jordan curve at infinity by Rosenberg and Spruck~\cite{RS94}. Chen and Schlenker~\cite[Theorem~1.2(ii)]{CS25} realize complete bounded conformal metrics of curvature in $[-1/\eps,0]$ on a quasidisc as third fundamental forms of boundaries of convex sets whose ideal boundary is a closed disc; there the conformal gluing with the complementary quasidisc is prescribed, and the ideal curve is part of the result. The recent paper~\cite{Sch26} treats closed surfaces of negative curvature, through equivariant immersions.

\emph{A point at infinity.} If $h$ is the lift of a metric on a torus and the surface is invariant under the corresponding group of parabolic isometries, the surface bounds a convex cusp, and existence and uniqueness are proved in~\cite[Corollary~3 and Theorem~11]{TomQ}. We use this existence result for our approximations. If $K_h=0$, the surface is flat and complete, and by Volkov and Vladimirova~\cite{VV71} and Sasaki~\cite{Sasaki73} complete flat surfaces are horospheres or equidistant surfaces of geodesics; hence in this case the point realization is a horosphere, and the answer was known.

For a strictly convex surface, $K_{\I}$ and $K_{\III}$ have the same sign, since $K_{\I}=K_{\III}/(1-K_{\III})$. Surfaces with one ideal point and nonnegative curvature have a classical theory. Epstein~\cite{Epstein87} proved that a complete embedded plane of nonnegative curvature has exactly one ideal point, and that a complete strictly convex immersed surface with one ideal point is embedded; Alexander and Currier~\cite{AC90}, see also~\cite{Currier89}, proved, with subharmonic functions on horospheres, that a complete embedded nonnegatively curved hypersurface has at most two ideal points, and two only if it is an equidistant surface of a geodesic. Bonini, Ma and Qing~\cite{BMQ18} proved embeddedness of complete nonnegatively curved hypersurfaces, up to coverings of equidistant surfaces, and Bonini, Qing and Zhu~\cite{BQZ16} studied horospherically convex hypersurfaces with one ideal point through conformal metrics. These papers do not prescribe a metric. Alexander and Currier observed that a noncompact, properly embedded, strictly convex hypersurface is a vertical graph over a domain in a horosphere centred at one of its ideal points, without a condition on the sign of the curvature; see the introduction of~\cite{BMQ17}. In Theorem~\ref{thm:point} the domain is the whole horosphere. For $K_h\ge0$ this belongs to the same circle of ideas, and we claim no novelty for it in that range.

\emph{The induced metric.} The analogous questions for the induced metric are~\cite[Questions~4.9 and~4.11]{Schlenker20}. Mesbah~\cite[Theorem~1.4]{Mesbah25} proves existence for complete conformal metrics with curvature in a compact subset of $(-1,0)$ whose derivatives are bounded with respect to the Poincar\'e metric, and for every Jordan curve at infinity. By results of Luo, Luo and Rao~\cite[Theorem~1.2]{LLR26} (for ideal boundaries of zero length) and of Zhao~\cite[Theorem~1.1]{Zhao26a}, \cite[Theorems~1.1--1.3]{Zhao26b}, intrinsic isometries between the boundaries of the convex sets considered there extend to isometries of $\HH^3$, and planar surfaces of curvature at least $-1$ with countably many ends are realized uniquely with ideal boundary components that are round discs or points. For the third fundamental form, see Theorem~\ref{thm:negative} and Section~\ref{sec:without}.

\subsection{Method}
The dual surface of a strictly convex surface is a spacelike surface in de Sitter space with induced metric $h$. Sequences of such surfaces either converge smoothly or fold along a geodesic; this alternative, due to Labourie~\cite{Lab89} and Schlenker~\cite{Schlenker96}, is the source of all our estimates. It implies that if the principal curvatures of realizations $f_n$ of metrics $h_n$ in one of our classes are not uniformly bounded, then suitably recentred convex sets converge to a complete geodesic. In \S\ref{sec:line} we show that in this situation $h_n$ has Jordan curves of length at most $2\pi+o(1)$ that bound discs of total curvature close to $2\pi$. In \S\ref{sec:curves} we show, by two minimization problems for the perimeter, that such a curve produces a simple closed geodesic of length at most $2\pi+o(1)$, which is excluded. This gives the bound on the principal curvatures (\S\ref{sec:bounds}).

For existence we approximate $h$ by metrics invariant under cocompact groups, Fuchsian groups for the disc and lattices for the plane (\S\ref{sec:approx}). The approximating metrics have uniformly bounded derivatives, and the results of \S\ref{sec:curves} show that they have no short closed geodesics. They have realizations by~\cite{TomQ}, and the uniform bounds allow a passage to the limit (\S\S\ref{sec:circle} and~\ref{sec:flat}). In the case of a circle one needs a bound on the distance to the plane $P$ of the circle; if it failed, a limit at points far from $P$ would be a point realization of a metric that is conformal to the disc, and this is impossible for surfaces with pinched principal curvatures.

In the case of a point, the logarithm $r$ of the radius of the tangent hemispheres satisfies a Monge--Amp\`ere equation that contains only derivatives of $r$, so uniqueness is a Liouville problem: the difference of two solutions must be constant. A strong maximum principle reduces this to the existence of a limit of the difference at infinity (\S\ref{sec:point}). In \S\ref{sec:decay} we prove that under~\eqref{eq:Q} the function $r+u$ has a limit for each solution. Section~\ref{sec:negative} proves Theorem~\ref{thm:negative}, and \S\ref{sec:open} contains open questions.
\space
\section{Preliminaries}\label{sec:prelim}

All metrics and surfaces are $C^\infty$. Results of~\cite{TomQ} are quoted as ``\cite[Lemma~14.3]{TomQ}'' and so on, with the numbering of version~4.

\subsection{Hyperbolic space and de Sitter space}
Let $\langle\cdot,\cdot\rangle$ be the Lorentzian product of $\R^{3,1}$. We use the hyperboloid model $\HH^3=\{\langle x,x\rangle=-1,\ x_0>0\}$ and de Sitter space $\dS^3=\{\langle y,y\rangle=1\}$, a Lorentzian manifold of curvature~$1$. A point $y\in\dS^3$ is identified with the oriented plane $y^\perp\cap\HH^3$ and with the closed half-space $H_y=\{x\in\HH^3:\langle x,y\rangle\le0\}$. If $\Omega\subset\HH^3$ is closed and convex, $z\in\partial\Omega$, $\langle z,y\rangle=0$ and $\Omega\subset H_y$, then $y$ is a supporting plane of $\Omega$ at $z$, and $y$ is its outward unit normal. All convex sets below have nonempty interior unless they arise as limits.

Let $f\colon M\to\HH^3$ be a realization of $h$, let $S=f(M)=\partial\Omega$, and let $\nu$ be the outward unit normal. The second fundamental form is $\II=\langle df,d\nu\rangle$, and the shape operator $B$ is defined by $d\nu=df\circ B$, so that $\II=\I(B\cdot,\cdot)>0$ and $\III=\I(B\cdot,B\cdot)=h$. The principal curvatures are $0<\kmin\le\kmax$. By the Gauss equation,
\begin{equation}\label{eq:gauss}
K_{\I}=-1+\det B,\qquad \det B=\frac1{1-K_h},\qquad K_{\I}=\frac{K_h}{1-K_h},\qquad K_{\I}\,dA_{\I}=K_h\,dA_h ,
\end{equation}
since $dA_h=\det B\,dA_{\I}$. In particular $K_h<1$ for every metric that has a realization.

The \emph{polar map} $\hat f=\nu\circ f\colon M\to\dS^3$ is a spacelike immersion with induced metric $h$. Its future unit normal is $f$, its second fundamental form with respect to $f$ is $\II_{\hat f}=\II$, and its shape operator is $\hat B=B^{-1}$, so that
\begin{equation}\label{eq:polar}
\II(X,Y)=h(B^{-1}X,Y),\qquad\det\hat B=1-K_h .
\end{equation}
Conversely, if a spacelike immersion $\hat f\colon M\to\dS^3$ has invertible shape operator, its future unit normal $f\colon M\to\HH^3$ is an immersion with unit normal $\hat f$ and $\III_f=\hat f^*g_{\dS^3}$~\cite[Lemma~14.2]{TomQ}. We write $\Hhat=\frac12\tr\hat B$ for the mean curvature of the polar map.

A set $\Omega\subset\HH^3$ that is closed, convex and unbounded contains geodesic rays from each of its points, and it contains the geodesic ray from each of its points to each point of $\partial_\infty\Omega$. We use the local Hausdorff topology on closed subsets of $\HH^3$, that is, Hausdorff convergence on compact sets, for which the space of closed subsets is compact. The limits of closed convex sets are closed and convex, or empty.

\subsection{Circle realizations}\label{sec:circlenormal}
Fix $n\in\dS^3$ and the plane $P=n^\perp\cap\HH^3$ with its hyperbolic metric $g_P$. Let $H^\pm$ be the two open half-spaces bounded by $P$, with $n$ pointing into $H^-$, let $C=\partial_\infty P$, and let $D^+$ be the open disc in $\partial_\infty\HH^3$ bounded by $C$ on the side of $H^+$. For $p\in P$ let $\gamma_p(s)=\cosh s\,p+\sinh s\,n$, the geodesic orthogonal to $P$ at $p$, which enters $H^-$ for $s>0$. For $t\ge0$ let $N_t=\bar H^+\cup\{x:d(x,P)\le t\}$, which is closed and convex. For $t>0$ let $y(p,t)$ be the plane orthogonal to $\gamma_p$ at $\gamma_p(t)$, oriented by $\gamma_p'(t)$.

Let $f$ be a circle realization with $\partial_\infty f(\D)=C$. By~\cite[Lemma~14.3]{TomQ}, after composing $f$ with the reflection in $P$ if necessary, the following hold; $f$ is then called \emph{normalized}.
\begin{enumerate}[label=(N\arabic*)]
\item\label{N1} $\partial_\infty\Omega=D^+\cup C$, $\Omega\supset\bar H^+$, and $S\subset H^-$.
\item\label{N2} Every tangent plane of $S$ has a common perpendicular with $P$. There are a diffeomorphism $\varphi\colon\D\to P$, the \emph{foot-point map}, and a function $v>0$ on $\D$, the \emph{support function}, with $\hat f(x)=y(\varphi(x),v(x))$, and
\begin{equation}\label{eq:foot}
\varphi^*g_P=\frac{h+dv\otimes dv}{\sinh^2v}.
\end{equation}
\item\label{N3} $\Omega$ is the intersection of the half-spaces $H_{\hat f(x)}$, $x\in\D$, and each plane $\hat f(x)$ meets $\Omega$ only at $f(x)$.
\item\label{N4} Let $\ell(x)=d(f(x),P)$. Then $v\le\ell$ and $\sup v=\sup\ell$, and $\ell\le b$ on $\D$ if and only if $\Omega\subset N_b$.
\end{enumerate}
By~\cite[Lemma~14.10]{TomQ}, the distance $\varrho(x)$ from $f(x)$ to the foot $\gamma_{\varphi(x)}(v(x))$ of the common perpendicular satisfies
\begin{equation}\label{eq:lambert}
|dv|_h=\sinh\varrho,\qquad\sinh\ell=\sinh v\,\cosh\varrho .
\end{equation}
With $w=\log\tanh(v/2)$, regarded as a function on $P$ through $\varphi$, one has $1+|dv|_h^2=(1-|dw|_{g_P}^2)^{-1}$~\cite[Lemma~14.9]{TomQ}. For $\eps>0$ put $a(\eps)=\arsinh\sqrt\eps$. We use the following results.

\begin{proposition}[{\cite[Proposition~14.18]{TomQ}}]\label{prop:lower}
Let $h$ be a complete metric on $\D$ with $K_h\ge-1/\eps$. Then every normalized circle realization of $h$ satisfies $v\ge a(\eps)$.
\end{proposition}

\begin{theorem}[{\cite[Theorem~14.24]{TomQ}}]\label{thm:uniqbd}
Let $h$ be a complete metric on $\D$ with $K_h\ge-1/\eps$ for some $\eps>0$. Two circle realizations of $h$ whose images lie within bounded distance of the planes bounded by their ideal circles are congruent.
\end{theorem}

\begin{proposition}[{\cite[Proposition~14.35]{TomQ}}]\label{prop:fuchs}
Let $\Gamma$ be a torsion-free cocompact group of orientation-preserving isometries of $(\D,h_0)$, and let $h$ be a $\Gamma$-invariant metric on $\D$ with $K_h<1$ whose closed geodesics are longer than $2\pi$. Then $h$ has a normalized circle realization.
\end{proposition}

\subsection{Cusps}
A convex \emph{cusp} is a closed convex set $G$ in the upper half-space, contained in $\{t\ge m\}$ for some $m>0$, that is invariant under the horizontal translations by a lattice $\Lambda\subset\R^2$ and contains the vertical upward rays from its points.

\begin{proposition}[{\cite[Corollary~3]{TomQ}}]\label{prop:cusp}
Let $d$ be a metric on the torus $T^2$ with $K_d<1$ and without contractible closed geodesics of length at most $2\pi$. Then there is a cusp $G$ with lattice $\Lambda$, with $C^\infty$ strictly convex boundary, such that $(\partial G/\Lambda,\III)$ is isometric to $(T^2,d)$.
\end{proposition}

\subsection{Compactness of spacelike surfaces}
The next two theorems concern isometric immersions of discs in de Sitter space. The alternative between smooth convergence and a fold along a geodesic goes back to Labourie's work on isometric immersions~\cite{Lab89}. The two statements are due to Schlenker~\cite[Th\'eor\`emes~5.5 and~5.6]{Schlenker96}; we quote them in the form given in~\cite{TomQ}. Let $O$ be an open disc. Spacelike immersions $F_n\colon O\to\dS^3$ are \emph{uniformly elliptic} if their shape operators satisfy $\det\hat B_n\ge\eps_0$ for some $\eps_0>0$ independent of $n$. This means that the curvature of $F_n^*g_{\dS^3}$ is at most $1-\eps_0$.

\begin{theorem}[{\cite[Th\'eor\`eme~5.5]{Schlenker96}; see \cite[Theorem~14.36]{TomQ}}]\label{thm:cptH}
Let $F_n\colon O\to\dS^3$ be uniformly elliptic spacelike immersions such that $F_n^*g_{\dS^3}\to g_\infty$ in $C^\infty$ and the integrals $\int_O\Hhat_n\,dA_n$ of the mean curvatures are bounded. Let $x_n\in O$ be such that $x_n$ and the $1$-jets of $F_n$ at $x_n$ converge. Then a subsequence of $F_n$ converges in $C^\infty$ on compact subsets of $O$ to an isometric immersion of $(O,g_\infty)$.
\end{theorem}

\begin{theorem}[{\cite[Th\'eor\`eme~5.6]{Schlenker96}; see \cite[Theorem~14.54]{TomQ}}]\label{thm:cptfold}
Let $F_n\colon O\to\dS^3$ be uniformly elliptic spacelike immersions such that $F_n^*g_{\dS^3}\to g_\infty$ in $C^\infty$. Let $x_n\to x_\infty$ in $O$ be such that the $1$-jets of $F_n$ at $x_n$ converge, and suppose that $F_n$ does not converge in $C^\infty$ on any neighbourhood of $x_\infty$. Then, after passing to a subsequence, there are a maximal geodesic $\gamma$ of $(O,g_\infty)$ through $x_\infty$ and a geodesic arc $\Gamma$ of $\dS^3$, both parametrized by arc length, with $F_n(\gamma(t))\to\Gamma(t)$ for every $t$.
\end{theorem}

In the second theorem $\Gamma$ is an arc of a great circle $\{\cos t\,e_1+\sin t\,e_2\}$ with orthonormal spacelike vectors $e_1,e_2$.

\begin{lemma}[{\cite[Lemma~14.55]{TomQ}}]\label{lem:fold}
Let $\Omega_n\subset\HH^3$ be closed convex sets with smooth boundary, and let $F_n\colon J\to\dS^3$ be maps from an interval of length greater than $\pi$ such that $F_n(t)$ is the outward normal of $\Omega_n$ at some boundary point. If $F_n(t)\to\cos t\,e_1+\sin t\,e_2$ for every $t\in J$, with $e_1,e_2$ orthonormal and spacelike, then every local Hausdorff limit of $\Omega_n$ is contained in $\HH^3\cap\{e_1,e_2\}^\perp$, which is empty or a complete geodesic.
\end{lemma}

We also use the following two lemmas. In the first one, $\D$ may be replaced by any surface diffeomorphic to it, in particular by $\C$.

\begin{lemma}[{\cite[Lemma~14.43]{TomQ}}]\label{lem:loop}
Every closed geodesic of a complete metric $g$ on $\D$ contains a geodesic loop that bounds a closed disc $\Delta$ with $\int_\Delta K_g\,dA_g>\pi$.
\end{lemma}

\begin{lemma}[{\cite[Lemma~14.65]{TomQ}}]\label{lem:tilt}
Let $\Omega\subset\HH^3$ be a closed convex set in the upper half-space model with $\infty\in\partial_\infty\Omega$, and let $p\in\partial\Omega$. Suppose that, in normal coordinates of $\HH^3$ of radius $r_0$ centred at $p$, $\partial\Omega$ contains the graph over a plane $T$ through $p$ of a function $F$ with $F(0)=0$, $dF(0)=0$ and $D^2F(0)\ge k_0>0$, whose $C^2$-norm and the Lipschitz constant of $D^2F$ are at most $\Lambda$. Then the angle $\beta$ between $T$ and the vertical ray from $p$ satisfies $\sin\beta\ge c(k_0,r_0,\Lambda)>0$.
\end{lemma}

\subsection{Two classes of metrics}\label{sec:classes}
We treat the disc and the plane together. Let $(M,g_0)$ be one of
\[
(\D,h_0),\qquad(\C,|dz|^2),
\]
and let $\sigma_0\in\{-1,0\}$ be the curvature of $g_0$. We write $B_0(x,r)$ for the balls of $g_0$, which are Euclidean discs in both cases, and $\Delta_0$ and $\nabla$ for the Laplacian and the Levi-Civita connection of $g_0$. For a conformal metric,
\begin{equation}\label{eq:confK}
K_{e^{2u}g_0}=e^{-2u}(\sigma_0-\Delta_0u).
\end{equation}
For $\bC=(C_k)_{k\ge0}$ and $\eps\in(0,\frac12]$ let $\cB_M(\bC,\eps)$ be the set of metrics $h=e^{2u}g_0$ on $M$ with $|\nabla^ku|\le C_k$ for all $k\ge0$ and $K_h\le1-\eps$. The class $\cG_M(\bC,\eps)$ of \S\ref{sec:intro} consists of the $h\in\cB_M(\bC,\eps)$ whose simple closed geodesics all have length at least $2\pi+\eps$. A \emph{realization} of $h\in\cB_M(\bC,\eps)$ means a circle realization if $M=\D$ and a point realization if $M=\C$.

\begin{lemma}\label{lem:class}
Let $h=e^{2u}g_0\in\cB_M(\bC,\eps)$.
\begin{enumerate}[label=(\alph*)]
\item If $m$ is an isometry of $(M,g_0)$, then $m^*h\in\cB_M(\bC,\eps)$, and if $h\in\cG_M(\bC,\eps)$, then $m^*h\in\cG_M(\bC,\eps)$.
\item Every sequence in $\cB_M(\bC,\eps)$ has a subsequence that converges in $C^\infty$ on compact sets to an element of $\cB_M(\bC,\eps)$.
\item We have $e^{-2C_0}g_0\le h\le e^{2C_0}g_0$. In particular $h$ is complete. Moreover $-K_\bC\le K_h\le1-\eps$ with $K_\bC:=e^{2C_0}(1+\sqrt2C_2)$, and for every realization of $h$
\begin{equation}\label{eq:detB}
\frac1{1+K_\bC}\le\det B\le\frac1\eps .
\end{equation}
\item A closed curve in $M$ of $h$-length at most $L$ is contained in the closed $g_0$-ball of radius $e^{C_0}L/2$ about each of its points, and so are the relatively compact components of its complement in $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) holds because $m^*h=e^{2u\circ m}g_0$ and $|\nabla^k(u\circ m)|=|\nabla^ku|\circ m$. On compact subsets of $M$ the bounds on the covariant derivatives give bounds on all partial derivatives of $u$; so (b) follows from the Arzel\`a--Ascoli theorem, and the pointwise bounds pass to the limit. In~(c) the first statement is $|u|\le C_0$. Since $|\Delta_0u|\le\sqrt2\,|\nabla^2u|\le\sqrt2C_2$, \eqref{eq:confK} gives the bound on $K_h$, and~\eqref{eq:detB} follows from~\eqref{eq:gauss}. For~(d), the $g_0$-length of the curve is at most $e^{C_0}L$, so the curve lies in the closed ball $\bar B_0(p,e^{C_0}L/2)$ about each of its points $p$. The complement of this ball in $M$ is connected, not relatively compact, and disjoint from the curve.
\end{proof}
\space
\section{Surfaces with one ideal point}\label{sec:point}

In this section we use the upper half-space model of $\HH^3$ with coordinates $(x,t)$, $x\in\R^2$, $t>0$, and ideal point $\infty$. For $c\in\R^2$ and $\rho>0$ let $D(c,\rho)$ be the open half-ball with centre $(c,0)$ and radius $\rho$. Its boundary hemisphere $\partial D(c,\rho)$ is a plane, which we orient so that $\HH^3\setminus D(c,\rho)$ is the half-space $H_y$ of the corresponding point $y\in\dS^3$. In the coordinates $(c,-\log\rho)$ this part of $\dS^3$ has the metric
\begin{equation}\label{eq:parslicing}
-d\tau^2+e^{2\tau}|dc|^2,\qquad\tau=-\log\rho
\end{equation}
\cite[Remark~14.7]{TomQ}; see also~\cite{Montiel03,SX12}. A set is \emph{upward closed} if it contains $(x,t')$ whenever it contains $(x,t)$ and $t'\ge t$. The group $\Stab(\infty)$ of isometries fixing $\infty$ consists of the maps $(x,t)\mapsto(e^aUx+\beta,e^at)$ with $a\in\R$, $U\in O(2)$, $\beta\in\R^2$. We write $\operatorname{dist}_E$ for the Euclidean distance in $\R^3$. The map
\begin{equation}\label{eq:klein}
\Psi(x,t)=\bigl(x,\tfrac12(|x|^2+t^2)\bigr)
\end{equation}
sends $\HH^3$ onto $\{(x,q):q>|x|^2/2\}$, and it maps $\partial D(c,\rho)$ into the plane $q=c\cdot x-\frac12(|c|^2-\rho^2)$ and vertical planes into vertical planes; hence it maps geodesically convex sets to convex sets.

\subsection{Normal form}
\begin{lemma}\label{lem:normalpt}
Let $\Omega\subset\HH^3$ be closed and convex with nonempty interior, and suppose that $S=\partial\Omega$ is a connected $C^\infty$ surface with $\II>0$ and $\partial_\infty S=\{\infty\}$.
\begin{enumerate}[label=(\alph*)]
\item We have $\partial_\infty\Omega=\{\infty\}$, $\Omega$ is upward closed, and $S$ is homeomorphic to $\R^2$.
\item Every tangent plane of $S$ is a hemisphere $\partial D(c,\rho)$ with $\Omega\cap D(c,\rho)=\emptyset$. For every $c\in\R^2$ there is exactly one point of $S$ whose tangent plane is centred at $c$, and the radius of this plane is $\rho(c)=\operatorname{dist}_E((c,0),\Omega)$.
\item Let $\cen\colon S\to\R^2$ map a point to the centre of its tangent plane. Then $\cen$ is a $C^\infty$ diffeomorphism, $\rho$ is $C^\infty$, and $|\nabla\rho|<1$. In the coordinate $c$ the third fundamental form of $S$ is $(|dc|^2-d\rho\otimes d\rho)/\rho^2$, and $w:=\frac12(|c|^2-\rho^2)$ satisfies $D^2w>0$. The point of $S$ with tangent plane $\partial D(c,\rho(c))$ is $(c-\rho\nabla\rho,\ \rho(1-|\nabla\rho|^2)^{1/2})$.
\item $\Omega=\bigcap_{c\in\R^2}(\HH^3\setminus D(c,\rho(c)))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In the projective model, the closure $\bar\Omega$ in $\R^3$ is a compact convex body, and its boundary is the topological sphere $\Sigma=S\sqcup\partial_\infty\Omega$. Since $\partial_\infty S=\{\infty\}$, $S$ is closed in $\Sigma\setminus\{\infty\}$. It is also open, and $\Sigma\setminus\{\infty\}$ is connected, so $S=\Sigma\setminus\{\infty\}$. Hence $\partial_\infty\Omega=\{\infty\}$ and $S$ is homeomorphic to $\R^2$. As $\Omega$ contains the geodesic rays from its points to $\infty$, it is upward closed.

(b) Let $T$ be the tangent plane of $S$ at $p$. If $T$ were vertical, it would contain the vertical ray from $p$. This ray lies in $\Omega$, and in the supporting plane $T$, so it lies in $S$, and $\II$ would vanish in its direction. Therefore $T=\partial D(c,\rho)$, and since $\Omega$ is upward closed, $\Omega\cap D(c,\rho)=\emptyset$. As $p\in\Omega$, $\rho=\operatorname{dist}_E((c,0),\Omega)$. Conversely, let $c\in\R^2$ and let $q_k\in\Omega$ be points whose Euclidean distance to $(c,0)$ tends to $d:=\operatorname{dist}_E((c,0),\Omega)$. After extraction, $q_k\to q\in\R^2\times[0,\infty)$. Since $\partial_\infty\Omega=\{\infty\}$, $q$ does not lie in $\{t=0\}$, so $q\in\Omega$ and $d>0$. The hemisphere $\partial D(c,d)$ supports $\Omega$ at $q\in S$, so it is the tangent plane of $S$ at $q$. If two points of $S$ had the same tangent plane, the geodesic segment between them would lie in this plane and in $\Omega$, hence in $S$, which contradicts $\II>0$.

(c) By~(b), $\cen$ is bijective. The outward normal $\nu$ is a smooth spacelike immersion of $S$ in $\dS^3$, and $(\cen,-\log\rho)$ are its coordinates in~\eqref{eq:parslicing}, so $\cen$ and $\rho\circ\cen$ are smooth. A spacelike surface is locally a graph over the $c$-plane, so $\cen$ is a local diffeomorphism, hence a diffeomorphism. By~\eqref{eq:parslicing} the third fundamental form is $-d\tau^2+e^{2\tau}|dc|^2$ with $\tau=-\log\rho(c)$, that is $(|dc|^2-d\rho\otimes d\rho)/\rho^2$, and since it is positive definite, $|\nabla\rho|<1$. The point of contact is the point of $\Omega$ nearest to $(c,0)$ in the Euclidean distance; it is unique, and the derivative of the distance function shows that its horizontal part is $c-\rho\nabla\rho$. Under~\eqref{eq:klein} the surface $S$ becomes a convex surface with positive definite second fundamental form, whose tangent plane at the image of $\cen^{-1}(c)$ is $q=c\cdot x-w(c)$. Thus near each point it is the graph of a smooth function $\phi$ with $D^2\phi>0$, $\cen$ corresponds to $\nabla\phi$, $w$ is locally the Legendre transform of $\phi$, and $D^2w=(D^2\phi)^{-1}>0$.

(d) A closed convex set is the intersection of the supporting half-spaces at its boundary points. By~(b) these are the sets $\HH^3\setminus D(c,\rho(c))$.
\end{proof}

A point realization is \emph{normalized} if its ideal point is $\infty$. Every point realization is normalized after an isometry of $\HH^3$. We call $\rho$ the \emph{dome radius}. In general $S$ is not a graph over the whole horizontal plane under the hypotheses of the lemma: the function $|x|^2/2+1/x_1$ on $\{x_1>0\}$ gives through~\eqref{eq:klein} the surface $t=(2/x_1)^{1/2}$ over a half-plane.

\subsection{The dome equation}
For a metric $h$ on a surface and a function $r$ put
\[
\Cr:=h+dr\otimes dr-\Hess_hr,\qquad\mu:=1+|dr|_h^2,
\]
and for a symmetric $2$-tensor $T$ put $\det_hT=\det(h^{-1}T)$.

\begin{lemma}\label{lem:dome}
Let $f\colon\R^2\to S$ be a normalized point realization of $h$, and put $r:=\log\rho\circ\cen\circ f$ and $\hat g:=e^{2r}(h+dr\otimes dr)$. Then:
\begin{enumerate}[label=(\roman*)]
\item $\hat g=(\cen\circ f)^*|dc|^2$; in particular $\hat g$ is flat and complete;
\item $\Cr=\mu^{1/2}\,\II_{\hat f}>0$ and $\mu=(1-|\nabla\rho|^2)^{-1}$;
\item $\det_h\Cr=(1-K_h)(1+|dr|_h^2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:normalpt}(c), $h=\rho^{-2}(|dc|^2-d\rho\otimes d\rho)=e^{-2r}|dc|^2-dr\otimes dr$ in the coordinate $c$. This is~(i), since $\cen\circ f$ is a diffeomorphism onto $\R^2$. The gradient of $\rho$ is an eigenvector of $h$ relative to $\rho^{-2}|dc|^2$ with eigenvalue $1-|\nabla\rho|^2$, so $|dr|^2_h=|\nabla\rho|^2/(1-|\nabla\rho|^2)$, and $\mu=(1-|\nabla\rho|^2)^{-1}$. The polar surface is the graph $\tau=-r$ in~\eqref{eq:parslicing}. By~\cite[Lemma~14.6 and Remark~14.7]{TomQ}, applied to the warped product~\eqref{eq:parslicing}, its second fundamental form with respect to the future unit normal is $\mu^{-1/2}\Cr$, and~(iii) holds. Since $\II_{\hat f}=\II_f>0$, this gives~(ii).
\end{proof}

We call $r$ the \emph{dome function} of $f$. By the lemma it solves
\begin{equation}\label{eq:dome}
\det\nolimits_h\Cr=(1-K_h)\bigl(1+|dr|_h^2\bigr),\qquad\Cr>0,\qquad e^{2r}(h+dr\otimes dr)\ \text{ complete}.
\end{equation}
Only derivatives of $r$ enter in the first two conditions. The dilations in $\Stab(\infty)$ add constants to $r$, and the Euclidean isometries of the horizontal plane do not change~$r$.

\begin{lemma}\label{lem:fromsol}
Let $h$ be a metric on $\R^2$, let $r\in C^\infty(\R^2)$ satisfy~\eqref{eq:dome}, and suppose that $|dr|_h\le C_1$ for a constant $C_1$. Then there is a normalized point realization of $h$ with dome function $r$. Its dome radius satisfies $|\nabla\rho|\le C_1(1+C_1^2)^{-1/2}<1$, and its image is the graph of a positive function over the whole horizontal plane.
\end{lemma}

\begin{proof}
By~\cite[Lemma~13.9(d)]{TomQ}, the first condition in~\eqref{eq:dome} says that $\hat g:=e^{2r}(h+dr\otimes dr)$ is flat. Since $\hat g$ is complete, there is an isometry $c\colon(\R^2,\hat g)\to(\R^2,|dc|^2)$. Let $\rho:=e^r\circ c^{-1}$ and $w:=\frac12(|c|^2-\rho^2)$. Then $h=c^*\bigl((|dc|^2-d\rho\otimes d\rho)/\rho^2\bigr)$. This is positive definite, so $|\nabla\rho|<1$. As above $|dr|_h^2=|\nabla\rho|^2/(1-|\nabla\rho|^2)$, which gives $|\nabla\rho|\le\theta_0:=C_1(1+C_1^2)^{-1/2}$. By~\cite[Lemma~13.10]{TomQ}, $\Cr$ is the pull-back by $c$ of $D^2w/(\rho^2(1-|\nabla\rho|^2))$, so $D^2w>0$.

Since $\rho(c)\le\rho(0)+\theta_0|c|$, we have
\[
w(c)\ge\tfrac12\bigl((1-\theta_0^2)|c|^2-2\theta_0\rho(0)|c|-\rho(0)^2\bigr).
\]
Thus $w$ is a smooth strictly convex function that grows faster than linearly. Hence $\nabla w$ is a diffeomorphism of $\R^2$, and the Legendre transform $\phi(x)=\sup_c(c\cdot x-w(c))$ is finite and smooth with $D^2\phi>0$~\cite{Rockafellar}. Taking $c=x$ gives $\phi(x)\ge\frac12(|x|^2+\rho(x)^2)>\frac12|x|^2$.

Put $\Omega:=\bigcap_c(\HH^3\setminus D(c,\rho(c)))$. A point $(x,t)$ lies in $\Omega$ if and only if $\frac12(|x|^2+t^2)\ge c\cdot x-w(c)$ for all $c$; hence $\Psi(\Omega)$ is the epigraph of $\phi$, and $S=\partial\Omega$ is the graph of the smooth positive function $(2\phi-|x|^2)^{1/2}$ over $\R^2$. It is strictly convex because $D^2\phi>0$. Since $\Omega\cap D(x,\rho(x))=\emptyset$, we have $t\ge\rho(x)$ for $(x,t)\in\Omega$, and $\rho$ is continuous and positive; so $\partial_\infty S=\{\infty\}$. The supporting plane of the epigraph of $\phi$ at the point over $x=\nabla w(c)$ is $q=c\cdot x'-w(c)$, so the tangent plane of $S$ at the corresponding point $X(c)$ is $\partial D(c,\rho(c))$. By Lemma~\ref{lem:normalpt}(c), $X\circ c$ is a point realization of $h$, and its dome function is $r$.
\end{proof}

\subsection{The role of the conformal type}
A metric on $\R^2$ is \emph{of type $\C$} if it is conformal to the Euclidean plane, and \emph{of type $\D$} if it is conformal to the disc. By the uniformization theorem exactly one of the two holds. The type is invariant under quasiconformal homeomorphisms.

\begin{lemma}\label{lem:type}
Let $f$ be a normalized point realization of a metric $h$ on $\R^2$ whose dome radius satisfies $|\nabla\rho|\le\theta_0<1$. Then $h$ is of type $\C$.
\end{lemma}

\begin{proof}
Through the diffeomorphism $\cen\circ f$ onto $\R^2$, $h$ becomes $(|dc|^2-d\rho\otimes d\rho)/\rho^2$. Its eigenvalues relative to $|dc|^2$ are $\rho^{-2}$ and $(1-|\nabla\rho|^2)\rho^{-2}$, and their ratio lies in $[1-\theta_0^2,1]$, so $\cen\circ f$ is a quasiconformal homeomorphism from $(\R^2,h)$ onto the Euclidean plane.
\end{proof}

\begin{proposition}\label{prop:complete}
Let $h$ be a metric on $\R^2$ of type $\C$, let $r\in C^\infty(\R^2)$ satisfy the first two conditions in~\eqref{eq:dome} and $|dr|_h\le C_1$, and let $\hat g=e^{2r}(h+dr\otimes dr)$. Suppose that there is an injective local isometry $c\colon(\R^2,\hat g)\to(\R^2,|dc|^2)$. Then $c$ is surjective; hence $\hat g$ is complete, and~\eqref{eq:dome} holds.
\end{proposition}

\begin{proof}
The map $c$ is a conformal diffeomorphism from $(\R^2,\hat g)$ onto a simply connected open set $U\subset\C$. The eigenvalues of $\hat g$ relative to $e^{2r}h$ are $1$ and $\mu\le1+C_1^2$, so the identity map from $(\R^2,h)$ to $(\R^2,\hat g)$ is quasiconformal. Hence $\hat g$ is of type $\C$, and so is $U$. Since a simply connected proper open subset of $\C$ is conformal to the disc by the Riemann mapping theorem, $U=\C$.
\end{proof}

Injectivity cannot be omitted here. The flat metric $|e^\zeta|^2|d\zeta|^2$ on $\C$ is of type $\C$ and not complete, and its developing map $e^\zeta$ is not injective. Injectivity passes to limits:

\begin{lemma}\label{lem:inj}
Let $c_n\colon\R^2\to\R^2$ be injective continuous maps that converge locally uniformly to a local homeomorphism $c_\infty$. Then $c_\infty$ is injective.
\end{lemma}

\begin{proof}
Suppose that $c_\infty(x)=c_\infty(x')=y$ with $x\ne x'$. Take disjoint closed discs $E\ni x$ and $E'\ni x'$ on which $c_\infty$ is injective. The degree at $y$ of $c_\infty$ on $E$ and on $E'$ is $\pm1$, so for large $n$ the map $c_n$ has nonzero degree at $y$ on both discs, and it takes the value $y$ in both. This contradicts injectivity.
\end{proof}

\subsection{Uniqueness as a Liouville property}
\begin{lemma}\label{lem:liouville}
Let $f_1,f_2$ be normalized point realizations of $h$ with dome functions $r_1,r_2$. If $r_1-r_2$ is constant, then $f_1=g\circ f_2$ for some $g\in\Stab(\infty)$. Conversely, if $f_1$ and $f_2$ are congruent, then $r_1-r_2$ is constant.
\end{lemma}

\begin{proof}
Let $r_1-r_2=a$, and let $\Omega_i$, $\cen_i$, $\rho_i$ belong to $f_i$, $c_i:=\cen_i\circ f_i$. By Lemma~\ref{lem:dome}(i), $c_1^*|dc|^2=e^{2a}c_2^*|dc|^2$. Therefore $\sigma:=c_1\circ c_2^{-1}$ is a similarity $\sigma(c)=e^aUc+\beta$, and $\rho_1\circ\sigma=e^a\rho_2$. The isometry $g(x,t)=(\sigma(x),e^at)$ maps $D(c,\rho_2(c))$ onto $D(\sigma(c),\rho_1(\sigma(c)))$, so $g(\Omega_2)=\Omega_1$ by Lemma~\ref{lem:normalpt}(d). It maps the point of $\partial\Omega_2$ whose tangent plane is centred at $c_2(x)$ to the point of $\partial\Omega_1$ whose tangent plane is centred at $c_1(x)$. That is, $g\circ f_2=f_1$. Conversely, an isometry $g$ with $f_1=g\circ f_2$ fixes $\infty$, so it lies in $\Stab(\infty)$ and changes the dome function by a constant.
\end{proof}

For a symmetric $2$-tensor $T$ on a surface with metric $h$ let $\adj_hT$ be the symmetric bilinear form on covectors that in an $h$-orthonormal frame is given by the adjugate matrix of $T$.

\begin{lemma}\label{lem:comparison}
Let $r_1,r_2$ be solutions of the first two conditions in~\eqref{eq:dome}, $\psi:=r_1-r_2$ and $T:=\frac12\bigl(\mathcal C_h(r_1)+\mathcal C_h(r_2)\bigr)>0$. Then
\begin{equation}\label{eq:comparison}
\langle\adj_hT,\Hess_h\psi\rangle=\bigl(\adj_hT-(1-K_h)h^{-1}\bigr)(dr_1+dr_2,d\psi).
\end{equation}
This is a linear equation for $\psi$ that is elliptic at every point, with continuous coefficients and without zeroth-order term.
\end{lemma}

\begin{proof}
For symmetric $2\times2$ matrices, $\det X-\det Y=\tr\bigl(\adj(\frac12(X+Y))(X-Y)\bigr)$. We apply this in an orthonormal frame to $X=\mathcal C_h(r_1)$ and $Y=\mathcal C_h(r_2)$. The difference $X-Y$ is the symmetrization of $(dr_1+dr_2)\otimes d\psi$ minus $\Hess_h\psi$. The difference of the right-hand sides of~\eqref{eq:dome} is $(1-K_h)\langle dr_1+dr_2,d\psi\rangle$. This gives~\eqref{eq:comparison}, and $T>0$ implies $\adj_hT>0$.
\end{proof}

\begin{corollary}\label{cor:limit}
Let $f_1,f_2$ be normalized point realizations of a metric $h$ on $\R^2$ with dome functions $r_1,r_2$. If $r_1-r_2$ has a limit at infinity, then $f_1$ and $f_2$ are congruent.
\end{corollary}

\begin{proof}
Let $\psi=r_1-r_2\to a$. If $\psi\not\equiv a$, then $\psi$ attains a maximum greater than $a$ or a minimum less than $a$. By Hopf's strong maximum principle~\cite{GT}, applied to~\eqref{eq:comparison} on coordinate discs, $\psi$ is constant, a contradiction. Thus $\psi\equiv a$, and Lemma~\ref{lem:liouville} applies.
\end{proof}
\space
\section{Sequences with unbounded principal curvatures}\label{sec:line}

Let $(M,g_0)$ be $(\D,h_0)$ or $(\C,|dz|^2)$, and fix $\bC$ and $\eps\in(0,\frac12]$. In this section we consider sequences $(h_n,f_n)$ with $h_n\in\cB_M(\bC,\eps)$ and $f_n$ a realization of $h_n$ in the sense of \S\ref{sec:classes}. We write $S_n=f_n(M)=\partial\Omega_n$ and $\nu_n$ for the outward normal. In both cases $S_n$ is a closed subset of $\HH^3$ homeomorphic to $\R^2$, and $\Omega_n$ is unbounded because $\partial_\infty S_n\ne\emptyset$. Constants may depend on $\bC$ and $\eps$, but not on $n$. This uniformity is needed for the existence proofs. For a single circle realization the results of \S\ref{sec:thetubes} are in~\cite[\S14.10]{TomQ}, and we follow the arguments given there.

\subsection{Recentring}
\begin{lemma}\label{lem:recentre}
Let $x_n\in M$, let $m_n$ be isometries of $(M,g_0)$ with $m_n(0)=x_n$, and let $A_n$ be isometries of $\HH^3$ such that $A_nf_n(x_n)$ converges to a point $p_0\in\HH^3$ and $A_n\nu_n(f_n(x_n))$ converges in $\dS^3$. Put $F_n:=A_n\circ\hat f_n\circ m_n$. After passing to a subsequence:
\begin{enumerate}[label=(\alph*)]
\item $m_n^*h_n\to g_\infty$ in $C^\infty$ on compact sets, and $g_\infty\in\cB_M(\bC,\eps)$;
\item $F_n$ is the polar map of the realization $A_n\circ f_n\circ m_n$ of $m_n^*h_n$, and the $1$-jets of $F_n$ at $0$ converge;
\item $A_n\Omega_n$ converges to a closed convex set $\Omega_\infty$ with $p_0\in\Omega_\infty$;
\item the $F_n$ are uniformly elliptic, and on $O_*:=B_0(0,2\pi e^{C_0})$ each half of a maximal $g_\infty$-geodesic of $O_*$ through $0$ has length at least $2\pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is Lemma~\ref{lem:class}. In~(b), $dF_n(0)$ is a linear isometry from $T_0M$ with the metric $m_n^*h_n$ onto the spacelike plane orthogonal to $A_nf_n(x_n)$ and $F_n(0)$. These points and the metrics at $0$ converge, so the $1$-jets stay in a compact set. (c) is the compactness of the space of closed sets. For~(d), $\det\hat B_n=1-K\ge\eps$ by~\eqref{eq:polar}. Each half of the geodesic has infinite length or leaves every compact subset of $O_*$, and $g_\infty\ge e^{-2C_0}g_0$.
\end{proof}

\subsection{Convergence to a geodesic}\label{sec:thetubes}
\begin{lemma}\label{lem:noray}
Let $A_n$ be isometries of $\HH^3$. No limit of a subsequence of $A_n\Omega_n$ is a geodesic ray.
\end{lemma}

\begin{proof}
Suppose that $A_n\Omega_n\to\Omega_\infty=\{\cosh s\,q+\sinh s\,e_0:s\ge0\}$ with a unit vector $e_0\perp q$. A supporting plane $y\in\dS^3$ of $\Omega_\infty$ that touches $\Omega_\infty$ at a point other than $q$ contains the geodesic of the ray, so it belongs to the great circle $\Gamma_0:=\spn(q,e_0)^\perp\cap\dS^3$. Let $\nu_1:=-e_0$. Then $\nu_1\notin\Gamma_0$, and $\nu_1^\perp\cap\Omega_\infty=\{q\}$.

\emph{Claim: there are $y_n\in A_nS_n$ with $y_n\to q$ whose outward normals converge to $\nu_1$.} For $s\in\R$ let $\nu_s':=\cosh s\,\nu_1+\sinh s\,q$. The planes $\nu_s'$ are the level sets $\{F=\tanh s\}$ of the function $F(z)=\langle z,\nu_1\rangle/(-\langle z,q\rangle)$. Let $a_n\in A_n\Omega_n$ with $a_n\to q$. We first show that points $w_n\in A_n\Omega_n$ with $F(w_n)\ge-o(1)$ converge to $q$. Otherwise, along a subsequence, $d(a_n,w_n)\ge d_1$ for some $d_1>0$. Write the segment from $a_n$ to $w_n$ as $\cosh s\,a_n+\sinh s\,e_n$, $0\le s\le T_n$, and let $\alpha_n:=\langle a_n,\nu_1\rangle\to0$ and $\beta_n:=\langle e_n,\nu_1\rangle$. Then $\langle w_n,\nu_1\rangle=\alpha_n\cosh T_n+\beta_n\sinh T_n$. Since $\langle w_n,\nu_1\rangle\ge-o(1)(-\langle w_n,q\rangle)\ge-o(1)\cosh T_n$ and $T_n\ge d_1$, we get $\beta_n\ge-o(1)$. After extraction $e_n\to e$ with $\langle e,\nu_1\rangle\ge0$. The point $\cosh d_1\,q+\sinh d_1\,e$ belongs to $\Omega_\infty$ and satisfies $\langle\cdot,\nu_1\rangle\ge0$. But $\langle\cdot,\nu_1\rangle<0$ on $\Omega_\infty\setminus\{q\}$, a contradiction.

Now let $\tau_n:=\sup_{A_n\Omega_n}F\ge F(a_n)\to0$. By what was just shown, maximizing sequences stay in a bounded set for large $n$, so the supremum is attained at some $y_n$, and $y_n\to q$. In particular $\tau_n\to0$. The plane $\nu'_{s_n}$ with $\tanh s_n=\tau_n$ supports $A_n\Omega_n$ at $y_n$, so it is the tangent plane there, and $\nu'_{s_n}\to\nu_1$. This proves the claim.

We recentre at the parameters $x_n$ with $A_nf_n(x_n)=y_n$, keeping $A_n$. By Lemma~\ref{lem:recentre} we may assume that $m_n^*h_n\to g_\infty$ and that the $1$-jets of $F_n$ at $0$ converge, with $F_n(0)\to\nu_1$.

Suppose first that a subsequence of $F_n$ converges in $C^\infty$ near $0$, to $F_\infty$. The points $A_nf_n(m_n(x))$ are the future unit normals of $F_n$ at $x$, so they converge to points $N(x)\in\Omega_\infty$, and $F_\infty(x)$ is a supporting plane of $\Omega_\infty$ at $N(x)$. For $x$ near $0$ we have $F_\infty(x)\notin\Gamma_0$, since $\Gamma_0$ is closed and $F_\infty(0)=\nu_1$; therefore $N(x)=q$. Hence $F_\infty$ maps a neighbourhood of $0$ isometrically into the unit sphere $q^\perp\cap\dS^3$, and $K_{g_\infty}=1$ there. This contradicts $K_{g_\infty}\le1-\eps$.

Otherwise Theorem~\ref{thm:cptfold} and Lemma~\ref{lem:recentre}(d) give a geodesic $\gamma$ of length at least $4\pi$ through $0$ and a great circle $\Gamma$ through $\nu_1$ with $F_n(\gamma(t))\to\Gamma(t)$. By Lemma~\ref{lem:fold}, $\Omega_\infty\subset\spn(\Gamma)^\perp$. Since $\Omega_\infty$ spans $\spn(q,e_0)$, we get $\Gamma=\Gamma_0$, although $\nu_1\in\Gamma\setminus\Gamma_0$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:toline}
Let $x_n\in M$ be such that $\kmax(f_n(x_n))\to\infty$. Let $A_n$ be isometries of $\HH^3$ such that $A_nf_n(x_n)=p_0$ and $A_n\nu_n(f_n(x_n))$ do not depend on $n$. Then a subsequence of $A_n\Omega_n$ converges to a complete geodesic $\cL$ through $p_0$.
\end{lemma}

\begin{proof}
We use the notation of Lemma~\ref{lem:recentre}. If a subsequence of $F_n$ converged in $C^\infty$ near $0$, the shape operators $\hat B_n(0)=B^{-1}(f_n(x_n))$ would converge to a positive semidefinite endomorphism with determinant $1-K_{g_\infty}(0)>0$. Then $\kmin(f_n(x_n))$ would be bounded below, and $\kmax=\det B/\kmin$ would be bounded by~\eqref{eq:detB}, a contradiction. Therefore Theorem~\ref{thm:cptfold} and Lemma~\ref{lem:fold} apply as in the previous proof, and $\Omega_\infty$ is contained in a complete geodesic $\cL$. The unbounded convex set $A_n\Omega_n$ contains a geodesic ray from $p_0$, and these rays subconverge, so $\Omega_\infty$ contains a ray from $p_0$. It is a ray or all of $\cL$, and Lemma~\ref{lem:noray} excludes a ray.
\end{proof}

In the situation of Lemma~\ref{lem:toline} we write $\Omega_n':=A_n\Omega_n$ and $S_n':=A_nS_n$. We parametrize $\cL$ by arc length with $\cL(0)=p_0$. Let $Q_s$ be the plane orthogonal to $\cL$ at $\cL(s)$, and let $e$ be the unit normal field of the foliation of $\HH^3$ by the planes $Q_s$, in the direction of increasing $s$. Let $\varrho$ be the distance to $\cL$. For $y\in S_n'$ let $\beta(y):=\arcsin\langle\nu(y),e\rangle$ be the tilt.

\begin{lemma}\label{lem:tubes}
In this situation fix $R>2$. For all large $n$ and all $|s|\le R-2$, $S_n'$ is transverse to $Q_s$, and $c_{n,s}:=S_n'\cap Q_s$ is a smooth convex Jordan curve that bounds the compact convex disc $\Omega_n'\cap Q_s$ in $Q_s$ and a compact disc $\Delta_{n,s}$ in $S_n'$. As $n\to\infty$, uniformly in $|s|\le R-2$, the diameter of $\Omega_n'\cap Q_s$, the length of $c_{n,s}$ and $\sup|\beta|$ on $S_n'\cap B(p_0,R)$ tend to $0$, and
\[
\int_{\Delta_{n,s}}K_{\I}\,dA_{\I}\longrightarrow2\pi .
\]
\end{lemma}

\begin{proof}
In $\bar B(p_0,R)$, $\Omega_n'$ is $\delta_n$-close to $\cL$ in the Hausdorff distance, with $\delta_n\to0$; thus $\Omega_n'$ has points on both sides of $Q_s$, near $\cL(s\pm1)$, and points of $Q_s$ near $\cL(s)$. Hence $Q_s$ is not a supporting plane, $S_n'$ is transverse to $Q_s$, and the convex set $\Omega_n'\cap Q_s$ has interior points in $Q_s$. A point of this set at distance more than $2\delta_n$ from $\cL(s)$ would be joined in it to a point near $\cL(s)$ by a segment, which would contain points of $\bar B(p_0,R)$ at distance more than $\delta_n$ from $\cL$. So $\Omega_n'\cap Q_s$ is compact, and its diameter tends to $0$. Its boundary $c_{n,s}$ is a smooth convex Jordan curve in a small disc, so its length tends to $0$. As $S_n'$ is homeomorphic to $\R^2$ and closed in $\HH^3$, $c_{n,s}$ bounds a unique compact disc $\Delta_{n,s}\subset S_n'$.

Let $y_n\in S_n'\cap\bar B(p_0,R)$. After extraction $y_n\to\cL(s^*)$ and $\nu(y_n)\to\nu$. Since $\nu(y_n)$ supports $\Omega_n'$, $\langle\cL(s),\nu\rangle\le0$ for all $s$, with equality at $s^*$. This function is a combination of $\cosh(s-s^*)$ and $\sinh(s-s^*)$, so it vanishes identically, $\nu$ is orthogonal to $\spn(\cL)$, and $\langle\nu,e\rangle=0$ at $\cL(s^*)$. This proves $\sup|\beta|\to0$.

Along $c_{n,s}$ let $n_Q$ be the outward unit conormal in $Q_s$ and $\kappa_Q\geq0$ the geodesic curvature in the totally geodesic plane $Q_s$. The normal $\nu$ is orthogonal to $c_{n,s}$, so $\nu=\cos\beta\,n_Q+\sin\beta\,e$, and the unit conormal of the curve in $S_n'$ is $\eta=-\sin\beta\,n_Q+\cos\beta\,e$, up to sign. The curvature vector of the curve in $\HH^3$ is $-\kappa_Qn_Q$, so its geodesic curvature in $S_n'$ is, up to sign, $\kappa_Q\sin\beta$. By the Gauss--Bonnet theorem in $Q_s$,
\begin{equation}\label{eq:GBQ}
\int_{c_{n,s}}\kappa_Q=2\pi+\area(\Omega_n'\cap Q_s),
\end{equation}
so the integral of $|\kappa_Q\sin\beta|$ tends to $0$. The Gauss--Bonnet theorem on $\Delta_{n,s}$ gives the last claim.
\end{proof}

\subsection{Short curves}
The next proposition transfers these curves to the metrics $h_n$. By~\eqref{eq:gauss}, the length of a curve for $h_n$ is the length of its image for $\III$.

\begin{proposition}\label{prop:necks}
Let $h_n\in\cB_M(\bC,\eps)$ and let $f_n$ be realizations of $h_n$. Suppose that the suprema of $\kmax$ on $f_n(M)$, which may be infinite, tend to $\infty$ as $n\to\infty$. Then, after passing to a subsequence, there are smooth Jordan curves $c_n\subset M$ that bound discs $\Delta_n\subset M$ such that
\[
L_{h_n}(c_n)\le2\pi+o(1),\qquad\int_{\Delta_n}K_{h_n}\,dA_{h_n}\to2\pi .
\]
\end{proposition}

\begin{proof}
There are $x_n\in M$ with $\kmax(f_n(x_n))\to\infty$, and after passing to a subsequence we are in the situation of Lemmas~\ref{lem:toline} and~\ref{lem:tubes}. Fix $R=4$ and let $|s|\le1$. All $o(1)$ below are uniform in $s$. We drop the index $n$, write $c'$ for the unit tangent of $c_s$ and $\beta'$ for the derivative of $\beta$ along $c_s$ by arc length for $\I$, and use $\nu=\cos\beta\,n_Q+\sin\beta\,e$ and the unit conormal $\eta=-\sin\beta\,n_Q+\cos\beta\,e$, where $\cos\beta>0$.

\emph{Step 1: the length for $\III$.} Since $Q_s$ is totally geodesic, $\nabla_{c'}e=0$ along $c_s$ and $\nabla_{c'}n_Q=\kappa_Qc'$; hence
\[
Bc'=\nabla_{c'}\nu=\kappa_Q\cos\beta\,c'+\beta'\,\eta .
\]
In particular $\II(c',c')=\kappa_Q\cos\beta$ and $\II(c',\eta)=\beta'$. With~\eqref{eq:GBQ} we obtain
\begin{equation}\label{eq:LIII}
L_{\III}(c_s)=\int_{c_s}|Bc'|\le\int_{c_s}(\kappa_Q+|\beta'|)=2\pi+\area(\Omega'\cap Q_s)+V(s),\qquad V(s):=\int_{c_s}|\beta'| .
\end{equation}
It remains to find $s$ with $V(s)\to0$. Since $\II>0$, $|\beta'|^2\le\II(c',c')\,\II(\eta,\eta)$. By the Cauchy--Schwarz inequality and~\eqref{eq:GBQ},
\begin{equation}\label{eq:V2}
V(s)^2\le(2\pi+o(1))\int_{c_s}\II(\eta,\eta).
\end{equation}

\emph{Step 2: integration over a slab.} By Lemma~\ref{lem:tubes}, for large $n$ the set $T:=S'\cap\bigcup_{|s|\le1}Q_s$ is a compact annulus foliated by the curves $c_s$. In Fermi coordinates about $\cL$ the metric of $\HH^3$ is $d\varrho^2+\sinh^2\!\varrho\,d\vartheta^2+\cosh^2\!\varrho\,ds^2$, so $\nabla s=e/\cosh\varrho$. The part of $e$ tangent to $S'$ is $\cos\beta\,\eta$, so the gradient of $s$ on $S'$ is $(\cos\beta/\cosh\varrho)\,\eta$, and by the coarea formula, for every function $F\ge0$,
\begin{equation}\label{eq:coarea}
\int_TF\,dA_{\I}=\int_{-1}^1\int_{c_s}F\,\frac{\cosh\varrho}{\cos\beta}\,ds\ \ge\ \int_{-1}^1\int_{c_s}F\,ds .
\end{equation}
On $T$ we have $\cosh\varrho/\cos\beta=1+o(1)$. With $F=1$ this shows that $\area_{\I}(T)\to0$.

\emph{Step 3: $\int_T\II(\eta,\eta)\,dA_{\I}\to0$.} Let $\phi:=\sin\beta=\langle\nu,e\rangle$. In Fermi coordinates, $\nabla_Ye=-\tanh\varrho\,\langle Y,e\rangle\,\partial_\varrho$ for every vector $Y$, so
\[
d\phi(\eta)=\langle B\eta,e\rangle+\langle\nu,\nabla_\eta e\rangle\ge\cos\beta\;\II(\eta,\eta)-\tanh\varrho .
\]
Hence $\int_T\cos\beta\,\II(\eta,\eta)\,dA_{\I}\le\int_Td\phi(\eta)\,dA_{\I}+o(1)$. By the divergence theorem,
\[
\int_Td\phi(\eta)\,dA_{\I}=\int_{\partial T}\phi\,\langle\eta,n_{\partial T}\rangle-\int_T\phi\,\dvg\eta\,dA_{\I}.
\]
The boundary term is at most $\sup_T|\phi|\,(L_{\I}(c_{-1})+L_{\I}(c_1))\to0$. As $\eta$ is the unit normal field of the foliation of $T$ by the curves $c_s$, $\dvg\eta=-\langle\eta,\nabla_{c'}c'\rangle=\kappa_Q\langle\eta,n_Q\rangle=-\kappa_Q\sin\beta$. By~\eqref{eq:coarea} and~\eqref{eq:GBQ},
\[
\Bigl|\int_T\phi\,\dvg\eta\,dA_{\I}\Bigr|\le\sup_T\sin^2\beta\;(1+o(1))\int_{-1}^1\int_{c_s}\kappa_Q\,ds\to0 .
\]
Since $\cos\beta\to1$ uniformly on $T$ and $\II(\eta,\eta)\ge0$, this proves the claim.

\emph{Step 4: conclusion.} By~\eqref{eq:V2}, \eqref{eq:coarea} and Step~3, $\int_{-1}^1V(s)^2\,ds\to0$, so for each $n$ there is $s_n\in[-1,1]$ with $V(s_n)\to0$. Let $c_n\subset M$ be the preimage of $c_{n,s_n}$ under $A_n\circ f_n$, and $\Delta_n$ the preimage of $\Delta_{n,s_n}$. By~\eqref{eq:LIII} and Lemma~\ref{lem:tubes}, $L_{h_n}(c_n)=L_{\III}(c_{n,s_n})\le2\pi+o(1)$. By~\eqref{eq:gauss} and Lemma~\ref{lem:tubes}, $\int_{\Delta_n}K_{h_n}dA_{h_n}=\int_{\Delta_{n,s_n}}K_{\I}\,dA_{\I}\to2\pi$.
\end{proof}

If $K_{h_n}\le0$ for all $n$, the second statement is impossible; hence in this case the principal curvatures are bounded without any further argument. The next section deals with positive curvature.
\space
\section{Short curves around large discs}\label{sec:curves}

Let $M\subset\R^2$ be the disc $\D$ or the plane $\C$. In this section we show that a short Jordan curve that bounds a large disc in $M$ produces a short closed geodesic. We fix $\kappa\in(0,1)$ and put
\[
a_*:=\frac{2\pi}\kappa,\qquad G(A):=(4\pi A-\kappa A^2)^{1/2}\quad\text{for }0\le A\le\frac{4\pi}\kappa .
\]
The function $G$ is concave, it is increasing on $[0,a_*]$, $G(0)=0$ and $G(a_*)=2\pi/\sqrt\kappa$. Thus for $0<a'\le a_*$
\begin{equation}\label{eq:Gconc}
G(x)\ge\frac{x}{a'}\,G(a')\qquad\text{for }0\le x\le a'.
\end{equation}
For a Jordan curve $J\subset M$ we write $\inte J$ for the bounded component of $\R^2\setminus J$, which is contained in $M$. Lengths $L(\cdot)$, areas $|\cdot|$, distances and balls $B(x,r)$ refer to a metric $h$ on $M$. In the terminology of this section, $\Delta$ is the disc bounded by $J$ if $\Delta=\inte J$.

\begin{proposition}\label{prop:short}
Let $h$ be a conformal metric on $M$ with $h\ge\lambda^2g_0$ for some $\lambda>0$, where $g_0$ is as in \S\ref{sec:classes}, and $K_h\le\kappa$. Let $0<a'\le a_*$, and let $J_0\subset M$ be a rectifiable Jordan curve with $|\inte J_0|\ge a'$ and $L(J_0)<G(a')$. Then $h$ has a smooth simple closed geodesic of length at most $L(J_0)$.
\end{proposition}

The proof occupies the rest of this section. We minimize the perimeter twice, first among curves that enclose $\inte J_0$ and then among sets of area at least $a'$ inside the first minimizer. The first minimizer is locally convex, so it is not an obstacle in the second problem, and the area constraint in the second problem is not active. We write $h=e^{2\psi}|dx|^2$ with $\psi\in C^\infty(M)$.

\subsection{Preparations}
\begin{lemma}\label{lem:bol}
Let $J\subset M$ be a rectifiable Jordan curve with $|\inte J|\le a_*$, and let $K_h\le\kappa$. Then $L(J)\ge G(|\inte J|)$.
\end{lemma}

\begin{proof}
For smooth $J$ this is the inequality of Bol and Fiala $L^2\ge4\pi A-\kappa A^2$ for simply connected domains~\cite{Bol41,Fiala41}; see~\cite{BZ88,Osserman78}. Let $J$ be rectifiable, and let $\Phi$ be a conformal map from the unit disc onto $\inte J$. By Carath\'eodory's theorem it extends to a homeomorphism of the closures. By the theorem of F.\ and M.\ Riesz, $\Phi'$ belongs to the Hardy space $H^1$, so the Euclidean arclength measures of the curves $J_\varrho=\Phi(\{|z|=\varrho\})$ converge to that of $J$ as $\varrho\to1$: $\Phi'(\varrho e^{i\vartheta})\to\Phi'(e^{i\vartheta})$ in $L^1(d\vartheta)$. Since $e^\psi$ is uniformly continuous on $\overline{\inte J}$, $L(J_\varrho)\to L(J)$. Also $|\inte J_\varrho|\to|\inte J|$, so the inequality for the smooth curves $J_\varrho$ passes to the limit.
\end{proof}

\emph{Sets of finite perimeter.} Let $\cK\subset M$ be a closed Euclidean disc. For $E\subset\cK$ of finite Euclidean perimeter put
\[
P_h(E):=\int_{\partial^*E}e^\psi\,d\mathcal H^1,\qquad|E|:=\int_Ee^{2\psi}\,dx,
\]
where $\partial^*E$ is the reduced boundary. On $\cK$ the function $e^\psi$ is bounded between two positive constants, so sets with bounded $P_h$ are precompact in $L^1(\cK)$, and $P_h$ is lower semicontinuous for convergence in $L^1$. All sets are considered up to null sets.

We use the following results of Ambrosio, Caselles, Masnou and Morel~\cite{ACMM01} on sets of finite perimeter in $\R^2$. They are statements about the measure $\mathcal H^1$ on reduced boundaries, so they hold for $P_h$ as well. A set of finite perimeter is \emph{indecomposable} if it is not the union of two disjoint sets of positive measure whose perimeters add up to its perimeter.
\begin{enumerate}[label=(A\arabic*)]
\item\label{A1} \cite[Theorem~1, Proposition~3]{ACMM01} A set $E$ of finite perimeter is the disjoint union of an at most countable family of indecomposable sets $E_i$ of positive measure, its \emph{components}, and $P_h(E)=\sum_iP_h(E_i)$. Every indecomposable subset of $E$ is contained in one of the components. At most one component has infinite Euclidean measure.
\item\label{A2} \cite[Definitions~2 and~3, Proposition~6]{ACMM01} Let $E$ be indecomposable of finite measure. The components of $\R^2\setminus E$ of finite measure are called the \emph{holes} of $E$, and the \emph{saturation} $\sat(E)$ is the union of $E$ and its holes. It is indecomposable without holes, and $P_h(\sat(E))\le P_h(E)$. If $F$ is indecomposable of finite measure and $|E\cap F|=0$, then $\sat(E)$ and $\sat(F)$ are disjoint or one contains the other.
\item\label{A3} \cite[Theorem~7]{ACMM01} An indecomposable set of finite positive measure without holes is, up to a null set, the interior of a rectifiable Jordan curve $J$, and $P_h(\inte J)=L(J)$.
\end{enumerate}
In particular $P_h(\inte J)=L(J)$ for every rectifiable Jordan curve $J$ in $\cK$.

\subsection{The shortest enclosing curve}
\begin{lemma}\label{lem:enclosing}
Let $h$ and $J_0$ be as in Proposition~\ref{prop:short}, and let $Z:=\overline{\inte J_0}$. There is a rectifiable Jordan curve $c_*\subset M$ with $Z\subset\overline{\inte c_*}$ that has minimal length among all rectifiable Jordan curves $J\subset M$ with $Z\subset\overline{\inte J}$. In particular $L(c_*)\le L(J_0)$ and $|\inte c_*|\ge|\inte J_0|$.
\end{lemma}

\begin{proof}
Let $E\subset M$ be a relatively compact set of finite perimeter that contains $\inte J_0$ up to a null set. We claim that there is a rectifiable Jordan curve $J$ with $Z\subset\overline{\inte J}$ and $L(J)\le P_h(E)$. Let $E_i$ be the components of $E$. Since $\chi_E=1$ on $\inte J_0$, the total variation of $\chi_E$ there vanishes, and by~\ref{A1} so does that of each $\chi_{E_i}$. Since $\inte J_0$ is connected, each $\chi_{E_i}$ is constant on it, so one component, $E_1$, contains $\inte J_0$. By~\ref{A2} and~\ref{A3}, $\sat(E_1)=\inte J$ for a rectifiable Jordan curve $J$ with $L(J)=P_h(\sat(E_1))\le P_h(E_1)\le P_h(E)$. The open set $\inte J_0$ is contained in $\inte J$ up to a null set, hence in $\overline{\inte J}$. Moreover $J\subset M$: the set $E$ lies in a closed Euclidean disc $\cK'\subset M$, and $\R^2\setminus\cK'$ is connected and has infinite measure, so it lies in the component of infinite measure of $\R^2\setminus E_1$. Hence $\sat(E_1)\subset\cK'$, and $J\subset\cK'$. This proves the claim.

Let $m$ be the infimum of the lengths in the lemma, and let $J_k$ be Jordan curves with $Z\subset\overline{\inte J_k}$, $L(J_k)\to m$ and $L(J_k)\le L(J_0)+1$. Fix $z_0\in Z$ and put $r_0:=(L(J_0)+1)/\lambda$. As in Lemma~\ref{lem:class}(d), $J_k$ and $\inte J_k$ lie in the closed $g_0$-ball of radius $r_0/2$ about every point of $J_k$, so $d_{g_0}(z_0,J_k)\le r_0/2$ and $\overline{\inte J_k}\subset\cK:=\bar B_0(z_0,r_0)$. This is a closed Euclidean disc in $M$. After extraction, $\inte J_k$ converges in $L^1(\cK)$ to a set $E$ that contains $\inte J_0$, and $P_h(E)\le m$. The claim gives a curve $c_*$ with $L(c_*)\le m$, as required.
\end{proof}

\subsection{The shortest curve around a large area}
\begin{lemma}\label{lem:large}
Let $h$, $J_0$, $a'$ be as in Proposition~\ref{prop:short}, let $c_*$ be as in Lemma~\ref{lem:enclosing}, and let $U_1:=\inte c_*$. There is a rectifiable Jordan curve $c_2\subset\bar U_1$ with $|\inte c_2|>a'$ and $L(c_2)\le L(c_*)$ that has minimal length among all rectifiable Jordan curves $J\subset\bar U_1$ with $|\inte J|\ge a'$.
\end{lemma}

\begin{proof}
Let $\cQ$ be the class of sets $E\subset\bar U_1$ of finite perimeter with $|E|\ge a'$. It contains $U_1$ and is closed in $L^1$. By compactness and lower semicontinuity, $P_h$ has a minimizer $E$ in $\cQ$, and $P_h(E)\le L(c_*)<G(a')$. Let $E_i$ be the components of $E$, and let $S_1,S_2,\dots$ be the maximal elements of the family $\{\sat(E_i)\}$. They are pairwise disjoint by~\ref{A2}, and every $\sat(E_i)$ is contained in one of them~\cite[Theorem~3 and Lemma~2]{ACMM01}. To see that maximal elements exist, note that along a strictly increasing chain of saturations the perimeters $P_h(E_i)$ are bounded below by the Euclidean isoperimetric inequality on $\bar U_1$, while $\sum_iP_h(E_i)<\infty$; so every chain is finite.

We have $S_i\subset\bar U_1$. Indeed, the open set $\R^2\setminus\bar U_1$ is connected and has infinite measure. As in the previous proof, it is contained in a single component of $\R^2\setminus E$, hence, by the second statement in~\ref{A1}, in the component of infinite measure of $\R^2\setminus E_j$ for every $j$. Thus no hole of $E_j$ meets $\R^2\setminus\bar U_1$ in a set of positive measure. By~\ref{A3}, $S_i=\inte J_i$ with a rectifiable Jordan curve $J_i$, and $J_i\subset\bar U_1$. Moreover
\[
\sum_i|S_i|\ge\sum_i|E_i|=|E|\ge a',\qquad\sum_iL(J_i)\le\sum_iP_h(E_i)=P_h(E)<G(a').
\]
If $|S_i|<a'$ for all $i$, then Lemma~\ref{lem:bol} and~\eqref{eq:Gconc} give
\[
P_h(E)\ge\sum_iG(|S_i|)\ge\frac{G(a')}{a'}\sum_i|S_i|\ge G(a'),
\]
a contradiction. Therefore $|S_i|\ge a'$ for some $i$. Then $S_i\in\cQ$ and $P_h(S_i)\le P_h(E)$, so $S_i$ is a minimizer, and we put $c_2:=J_i$. Since $\inte J\in\cQ$ for every curve $J$ as in the statement, $c_2$ has minimal length among them. If $|\inte c_2|=a'$, then $L(c_2)\ge G(a')>L(c_*)\geq L(c_2)$ by Lemma~\ref{lem:bol}, a contradiction.
\end{proof}

\subsection{The chord property}
Choose $\rho_0>0$ with $\rho_0<\frac13\min(\diam c_*,\diam c_2)$ such that, for every $x$ in a compact neighbourhood of $\bar U_1$, every ball $B(x,r)$ with $r\le\rho_0$ is strongly convex. This means that the ball is diffeomorphic to a disc and that any two of its points are joined by a unique minimizing geodesic of $h$, which is contained in the ball. For two points $x,y$ at distance less than $\rho_0$ let $[x,y]$ be the minimizing geodesic between them, and $(x,y)$ its interior.

\begin{lemma}\label{lem:chord}
Let $c=c_*$ or $c=c_2$, and let $U:=\inte c$. There is $r_1(c)>0$ such that $[x,y]\subset\bar U$ for all $x,y\in\bar U$ with $d(x,y)<r_1(c)$.
\end{lemma}

\begin{proof}
We prove the lemma first for $c_*$ and then for $c_2$. Let $p\in c$. Choose an open arc $\alpha_p$ of $c$ that contains $p$ and whose closure is contained in $B(p,\rho_0/3)$. The distance $\delta$ from $p$ to $c\setminus\alpha_p$ is positive. Let $r(p):=\frac13\min(\rho_0/3,\delta)$, and if $c=c_2$, decrease $r(p)$ so that also $r(p)\le\frac12r_1(c_*)$.

We claim that $[x,y]\subset\bar U$ for all $x,y\in\bar U\cap B(p,r(p))$. The geodesic $[x,y]$ lies in $B(p,r(p))$. If it is not contained in $\bar U$, let $(u,u')$ be a component of $[x,y]\setminus\bar U$ and $\sigma:=[u,u']$. Then $u,u'\in c\cap B(p,r(p))\subset\alpha_p$. Let $\alpha\subset\alpha_p$ be the arc of $c$ from $u$ to $u'$, and $\alpha^c$ the complementary closed arc. The three arcs $\alpha$, $\alpha^c$, $\sigma$ have the same endpoints and are otherwise disjoint. By the theorem on $\theta$-curves, the complement of their union in $\R^2$ has three components, which are bounded by $\alpha\cup\alpha^c=c$, $\alpha\cup\sigma$ and $\alpha^c\cup\sigma$ respectively. The curve $\alpha\cup\sigma$ is contained in the disc $B(p,\rho_0/3)$, so $V:=\inte(\alpha\cup\sigma)\subset B(p,\rho_0/3)$. Since $\diam c>3\rho_0$, the arc $\alpha^c$ contains points outside this disc, so it does not meet $V$. Hence $V$ is one of the three components, it is different from $U$, and it is bounded. It follows that $c':=\alpha^c\cup\sigma$ is a Jordan curve with $\inte c'=U\cup V\cup\alpha^\circ$, where $\alpha^\circ$ is $\alpha$ without its endpoints. In particular $\inte c'\supset U$.

The curve $c'$ is admissible in the minimization problem that defines $c$. For $c=c_*$ this holds because $\overline{\inte c'}\supset\bar U\supset Z$. For $c=c_2$ we have $d(u,u')<2r(p)\le r_1(c_*)$, so $\sigma\subset\bar U_1$ by the lemma for $c_*$, hence $c'\subset\bar U_1$, and $|\inte c'|\ge|U|\ge a'$. Therefore $L(c)\le L(c')$, that is, $L(\alpha)\le L(\sigma)=d(u,u')$. Thus $\alpha$ is a minimizing geodesic from $u$ to $u'$, and by uniqueness $\alpha=\sigma$. But $\sigma$ meets $c$ only in its endpoints, a contradiction. This proves the claim.

The compact set $c$ is covered by finitely many balls $B(p_k,\frac12r(p_k))$. Let $r_1(c):=\frac12\min_kr(p_k)$. If $x,y\in\bar U$, $d(x,y)<r_1(c)$ and $[x,y]\not\subset\bar U$, then $[x,y]$ meets $c$ in a point of some $B(p_k,\frac12r(p_k))$; hence $x,y\in B(p_k,r(p_k))$, which contradicts the claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:short}]
We show that $c_2$ is a closed geodesic. Let $U_2:=\inte c_2$ and $\eta_0:=|U_2|-a'>0$. Choose $\rho_1\in(0,\rho_0/3]$ such that $|B(x,2\rho_1)|<\eta_0$ for all $x\in\bar U_1$. Then choose $r_2>0$ with $r_2<\min(\rho_1,r_1(c_2),\frac13\diam c_2)$ so small that for every $u\in c_2$ the set $c_2\cap B(u,3r_2)$ is contained in an arc $A_u$ of $c_2$ of diameter less than $\rho_1$. This is possible because the inverse of a parametrization of $c_2$ is uniformly continuous.

Let $\alpha$ be an arc of $c_2$ of length less than $r_2$ with endpoints $u,u'$, and let $\sigma:=[u,u']$. By Lemma~\ref{lem:chord}, $\sigma\subset\bar U_2$. We show that $\alpha=\sigma$.

Suppose first that the interior of $\sigma$ does not meet $c_2$. Then it is contained in $U_2$. Let $\alpha^c$ be the complementary arc and $V:=\inte(\alpha\cup\sigma)$. As $\alpha\cup\sigma\subset B(u,\rho_1)$, we have $V\subset B(u,\rho_1)$, and as in the previous proof the theorem on $\theta$-curves shows that $U_2\setminus\sigma$ has the two components $V$ and $\inte(\alpha^c\cup\sigma)$. The Jordan curve $\alpha^c\cup\sigma$ is contained in $\bar U_2\subset\bar U_1$, and its interior has area $|U_2|-|V|>a'$. By the minimality of $c_2$, $L(\alpha)\le L(\sigma)=d(u,u')$, so $\alpha=\sigma$, a contradiction since the interior of $\alpha$ lies in $c_2$.

Thus the interior of $\sigma$ meets $c_2$. If $\sigma\not\subset c_2$, let $(v,v')$ be a component of $\sigma\setminus c_2$. Then $v,v'\in c_2\cap B(u,r_2)\subset A_u$. The arc $\alpha'$ of $A_u$ from $v$ to $v'$ and $\sigma':=[v,v']$ are contained in $B(u,\rho_1)$. The argument just given, with $\alpha'$, $\sigma'$ and $B(u,\rho_1)$, leads to $\alpha'=\sigma'$, which contradicts $(v,v')\cap c_2=\emptyset$. Therefore $\sigma\subset c_2$, and $\sigma$ is one of the two arcs of $c_2$ from $u$ to $u'$. The arc other than $\alpha$ has length $L(c_2)-L(\alpha)>2\diam c_2-r_2>r_2>d(u,u')$, so $\sigma=\alpha$.

Hence every arc of $c_2$ of length less than $r_2$ is a minimizing geodesic. It follows that $c_2$ is a smooth closed geodesic, it is simple, and $L(c_2)\le L(c_*)\le L(J_0)$.
\end{proof}

\begin{corollary}\label{cor:nocurves}
Let $h\in\cG_M(\bC,\eps)$ and $\kappa:=1-\eps$. Let $0<a'\le2\pi/\kappa$ with $G(a')>2\pi+\eps$. Then $L(J)\ge2\pi+\eps$ for every rectifiable Jordan curve $J\subset M$ with $|\inte J|\ge a'$. In particular this holds for $a'=2\pi/\kappa$.
\end{corollary}

\begin{proof}
If $L(J)<2\pi+\eps$, Proposition~\ref{prop:short} gives a simple closed geodesic of length less than $2\pi+\eps$, which does not exist. For the last statement, $(1+\frac\eps2)^2(1-\eps)=1-\frac34\eps^2-\frac14\eps^3<1$, so
\begin{equation}\label{eq:margin}
G(2\pi/\kappa)=\frac{2\pi}{\sqrt{1-\eps}}>2\pi+\pi\eps>2\pi+\eps .\qedhere
\end{equation}
\end{proof}
\space
\section{Uniform bounds on the principal curvatures}\label{sec:bounds}

As in \S\ref{sec:classes}, $M$ is $\D$ or $\C$, and realizations are circle realizations for $M=\D$ and point realizations for $M=\C$.

\begin{theorem}\label{thm:unif}
For every $\bC$ and $\eps\in(0,\frac12]$ there are constants $0<k_0\le k_1<\infty$, $c_m<\infty$ $(m\ge1)$, $r_0>0$ and $\Lambda<\infty$, depending only on $\bC$ and $\eps$, such that every realization $f$ of every $h\in\cG_M(\bC,\eps)$ has the following properties. Let $S=f(M)=\partial\Omega$.
\begin{enumerate}[label=(\alph*)]
\item The principal curvatures lie in $[k_0,k_1]$.
\item $|\nabla_h^m(B^{-1})|_h\le c_m$ for all $m\ge1$.
\item For every $z\in S$, in normal coordinates of $\HH^3$ of radius $2r_0$ centred at $z$, the component through $z$ of the intersection of $S$ with the cylinder of height $r_0$ over the disc of radius $r_0$ in $T_zS$ is the graph of a function $F$ on this disc with $F(0)=0$, $dF(0)=0$, $D^2F(0)\ge k_0$ and $\|F\|_{C^3}\le\Lambda$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Suppose that $\kmax$ is not bounded by a constant depending only on $\bC$ and $\eps$. Then there are $h_n\in\cG_M(\bC,\eps)$ and realizations $f_n$ of $h_n$ with $\sup_M\kmax(f_n)\ge n$ for every $n\geq1$. Let $c_n$ and $\Delta_n=\inte c_n$ be as in Proposition~\ref{prop:necks}, and let $\kappa:=1-\eps$. Since $K_{h_n}\le\kappa$,
\[
\kappa\,|\Delta_n|_{h_n}\ge\int_{\Delta_n}K_{h_n}\,dA_{h_n}\ge2\pi-o(1).
\]
Therefore $|\Delta_n|_{h_n}\ge a'$ for every $a'<2\pi/\kappa$ and large $n$. By~\eqref{eq:margin} and continuity we can fix $a'<2\pi/\kappa$ with $G(a')>2\pi+\eps$. Corollary~\ref{cor:nocurves} gives $L_{h_n}(c_n)\ge2\pi+\eps$, whereas $L_{h_n}(c_n)\le2\pi+o(1)$, a contradiction. Hence $\kmax\le k_1$ with $k_1=k_1(\bC,\eps)\geq1$. By~\eqref{eq:detB}, $\kmin\ge k_0:=((1+K_\bC)k_1)^{-1}$.

(b) Suppose that for some $m$ there are $h_n\in\cG_M(\bC,\eps)$, realizations $f_n$ of $h_n$ and points $x_n$ with $|\nabla^m(B^{-1})|_{h_n}(x_n)\to\infty$. We apply Lemma~\ref{lem:recentre} to $x_n$. Since $\Hhat\le1/k_0$ by~(a), on every ball $B_0(0,R)$ the integrals of the mean curvatures of $F_n$ are at most $k_0^{-1}e^{2C_0}\area_{g_0}(B_0(0,R))$. By Theorem~\ref{thm:cptH} a subsequence of $F_n$ converges in $C^\infty$ near $0$, so $|\nabla^m\hat B|$ at $0$ stays bounded for these maps. Since $m_n$ and $A_n$ are isometries, this is the value at $x_n$, a contradiction.

(c) By~(a) and~(b) all covariant derivatives of $B$ with respect to $h$ are bounded. The metrics $\I=h(B^{-1}\cdot,B^{-1}\cdot)$ and $h$ are uniformly equivalent, and the difference of their Levi-Civita connections is bounded in terms of $B$ and $\nabla_hB$. Therefore $|\II|_{\I}$ and $|\nabla^{\I}\II|_{\I}$ are bounded by constants depending only on $\bC$ and $\eps$. A surface in $\HH^3$ that is closed as a subset and satisfies such bounds is locally the graph of a function with controlled $C^3$-norm over discs of a fixed radius in its tangent planes. The bound $D^2F(0)\ge k_0$ is $\II\ge k_0\I$.
\end{proof}

If $K_h\le0$ for all metrics considered, the contradiction in~(a) follows directly from Proposition~\ref{prop:necks}, and \S\ref{sec:curves} is not needed.

\begin{corollary}\label{cor:tilt}
There is $\theta_0<1$, depending only on $\bC$ and $\eps$, such that the dome radius of every normalized point realization of every $h\in\cG_\C(\bC,\eps)$ satisfies $|\nabla\rho|\le\theta_0$. More generally, if a normalized point realization of any metric satisfies~(c) of Theorem~\ref{thm:unif} with constants $(k_0,r_0,\Lambda)$, then $|\nabla\rho|\le\theta_0$ with $\theta_0=\theta_0(k_0,r_0,\Lambda)<1$.
\end{corollary}

\begin{proof}
Let $p\in S$ and let $T=\partial D(c,\rho(c))$ be the tangent plane at $p$. Since $\infty\in\partial_\infty\Omega$, Lemma~\ref{lem:tilt} applies. The angle $\beta$ between $T$ and the vertical ray from $p$ satisfies $\sin\beta=t(p)/\rho(c)$, where $t(p)$ is the height of $p$, and $t(p)=\rho(1-|\nabla\rho|^2)^{1/2}$ by Lemma~\ref{lem:normalpt}(c); hence $(1-|\nabla\rho|^2)^{1/2}\ge c(k_0,r_0,\Lambda)$.
\end{proof}
\space
\section{Approximation by periodic metrics}\label{sec:approx}

A group $\Gamma$ of isometries of $(M,g_0)$ will be a torsion-free cocompact Fuchsian group if $M=\D$, and the group of translations by a lattice in $\R^2$ if $M=\C$.

\begin{proposition}\label{prop:approx}
Let $\bC$ and $\eps\in(0,\frac12]$ be given. There are $\bC'$, depending only on $\bC$, and $L_0\ge1$, depending only on $C_0$, $\eps$ and $M$, such that for every $h=e^{2u}g_0\in\cG_M(\bC,\eps)$ and every $R\ge1$ there are a group $\Gamma$ as above and a $\Gamma$-invariant metric $h_R=e^{2W}g_0$ on $M$ with
\begin{enumerate}[label=(\roman*)]
\item $h_R=h$ on $B_0(0,R)$;
\item $h_R\in\cB_M(\bC',\frac\eps2)$;
\item every closed geodesic of $h_R$ has length at least $2\pi+\eps$; in particular $h_R\in\cG_M(\bC',\frac\eps2)$.
\end{enumerate}
\end{proposition}

The metric $h_R$ is obtained by gluing $h$ with a large constant multiple of $g_0$ outside a ball. The gluing uses a regularized maximum. It increases the metric and does not increase the positive part of the curvature by more than a small amount. We first define the regularized maximum and prove two lemmas.

Let $\beta\colon\R\to\R$ be smooth, even and convex with $\beta(t)=|t|$ for $|t|\ge1$, and put, for $\eta>0$,
\begin{equation}\label{eq:regmax}
\cM_\eta(s_1,s_2):=\tfrac12(s_1+s_2)+\tfrac\eta2\,\beta\Bigl(\frac{s_1-s_2}\eta\Bigr).
\end{equation}
Then $\max(s_1,s_2)\le\cM_\eta(s_1,s_2)\le\max(s_1,s_2)+\frac\eta2\beta(0)$, and $\cM_\eta(s_1,s_2)=\max(s_1,s_2)$ if $|s_1-s_2|\ge\eta$. We choose $\beta$ with $\beta(0)\le1$. The partial derivatives $\cM_1,\cM_2$ of $\cM_\eta$ take values in $[0,1]$ and satisfy $\cM_1+\cM_2=1$. The function $\cM_\eta$ is convex. Moreover $\beta-t\beta'\ge0$, since this function has derivative $-t\beta''$ and vanishes for $|t|\ge1$. Thus we have for functions $u_1,u_2$
\begin{equation}\label{eq:regmaxD}
\Delta_0\,\cM_\eta(u_1,u_2)\ge\cM_1\Delta_0u_1+\cM_2\Delta_0u_2,\qquad\cM_1u_1+\cM_2u_2\le\cM_\eta(u_1,u_2).
\end{equation}

\begin{lemma}\label{lem:distance}
Let $\varrho(x):=d_{g_0}(0,x)$. For every $k\ge1$ the derivative $\nabla^k\varrho$ is bounded on $\{\varrho\ge1\}$.
\end{lemma}

\begin{proof}
In polar coordinates $g_0=d\varrho^2+s(\varrho)^2d\vartheta^2$ with $s=\sinh$ or $s=\id$. For the orthonormal coframe $\omega^1=d\varrho$, $\omega^2=s\,d\vartheta$ and $q:=s'/s$ one has $\nabla\omega^1=q\,\omega^2\otimes\omega^2$ and $\nabla\omega^2=-q\,\omega^2\otimes\omega^1$. The function $q$ equals $\coth\varrho$ or $1/\varrho$, and $q'=1-q^2$ or $q'=-q^2$. By induction the coefficients of $\nabla^k\varrho$ in this coframe are polynomials in $q$, and $q$ is bounded on $\{\varrho\ge1\}$.
\end{proof}

\begin{lemma}\label{lem:kling}
Let $g$ be a complete metric on $M$ with $K_g\le\kappa$, $\kappa\in(0,1)$, that is invariant under a group acting cocompactly by isometries of $g$. Let $0<L\le2\pi/\sqrt\kappa$. If every simple closed geodesic of $g$ has length at least $L$, then every closed geodesic of $g$ has length at least $L$.
\end{lemma}

\begin{proof}
The injectivity radius $\inj(x)\in(0,\infty]$ is continuous and invariant, so its infimum $\iota$ is attained at a point $x_0$. If $\iota=\infty$, there are no closed geodesics. Let $\iota<\infty$. Every closed geodesic $c$ has length at least $2\iota$: otherwise its two halves from $x=c(0)$ would be geodesics with the same endpoints of length less than $\inj(x)$, so they would coincide, and $c$ would reverse its direction at $x$. So we may assume that $\iota<\pi/\sqrt\kappa$. Let $q$ be a cut point of $x_0$ with $d(x_0,q)=\iota$. By the Rauch comparison theorem $q$ is not conjugate to $x_0$ along a minimizing geodesic. By Klingenberg's lemma~\cite[Lemma~5.6]{CE75} there are exactly two minimizing geodesics from $x_0$ to $q$, and they form a geodesic loop at $x_0$ that is smooth at $q$. Since $\inj(q)\ge\iota=d(q,x_0)$, $x_0$ is a cut point of $q$ at minimal distance, and the same lemma at $q$ shows that the loop is smooth at $x_0$. Therefore the two geodesics form a closed geodesic of length $2\iota$. Two different minimizing geodesics from $x_0$ to $q$ meet only at their endpoints, so this closed geodesic is simple. Hence $2\iota\ge L$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:approx}]
Let $\chi\colon\R\to[0,1]$ be a smooth nondecreasing function with $\chi=0$ on $(-\infty,0]$ and $\chi=1$ on $[1,\infty)$, and put $\varrho=d_{g_0}(0,\cdot)$. For $L\ge1$ let
\[
\varsigma:=-(C_0+1)+2(C_0+1)\,\chi\Bigl(\frac{\varrho-R}L\Bigr),\qquad w:=\cM_{1/2}(u,\varsigma).
\]

\emph{Values and derivatives.} On $B_0(0,R)$ we have $\varsigma=-(C_0+1)\le u-1$, so $w=u$. Outside $B_0(0,R+L)$ we have $\varsigma=C_0+1\ge u+1$, so $w=C_0+1$. Everywhere $u\le w\le C_0+2$. The function $\varsigma$ is constant for $\varrho<R$, where $R\ge1$, and the derivatives of $\chi((s-R)/L)$ with respect to $s$ are bounded independently of $R$ and $L\ge1$. By Lemma~\ref{lem:distance} and the chain rule there is $\bC'$, depending only on $\bC$, with $|\nabla^kw|\le C_k'$ for all $k\ge0$.

\emph{Curvature.} In polar coordinates $\Delta_0\varsigma=\varsigma''+q\varsigma'$ with $q>0$ as in the proof of Lemma~\ref{lem:distance}, and $\varsigma'\ge0$, so $\Delta_0\varsigma\ge-\delta_L$ with $\delta_L:=2(C_0+1)\sup|\chi''|\,L^{-2}$. By~\eqref{eq:confK}, \eqref{eq:regmaxD} and $\cM_1+\cM_2=1$,
\begin{equation}\label{eq:Kglue}
e^{2w}K_{e^{2w}g_0}=\sigma_0-\Delta_0w\le\cM_1(\sigma_0-\Delta_0u)+\cM_2(\sigma_0-\Delta_0\varsigma)\le\cM_1e^{2u}K_h+\delta_L .
\end{equation}
Let $K_h^+:=\max(K_h,0)$. Since $w\ge u$ and $w\ge-C_0$, \eqref{eq:Kglue} gives
\begin{equation}\label{eq:Kglue2}
K_{e^{2w}g_0}\le K_h^++e^{2C_0}\delta_L,\qquad K_{e^{2w}g_0}\,dA_{e^{2w}g_0}\le K_h^+\,dA_h+\delta_L\,dA_{g_0}.
\end{equation}

\emph{Choice of $L$.} Let $\kappa:=1-\eps$ and $\zeta_0:=e^{C_0}(2\pi+1)$, let $V_0$ be the $g_0$-area of a ball of radius $\zeta_0$, and let $\tau_L:=\delta_LV_0/\kappa$. We choose $L=L_0\geq 1$ so large that $e^{2C_0}\delta_L\le\frac\eps2$ and $G(2\pi/\kappa-\tau_L)>2\pi+\eps$. The latter is possible by~\eqref{eq:margin}. This choice depends only on $C_0$, $\eps$ and $M$.

\emph{Periodization.} Let $\Gamma$ be a group as above with $d_{g_0}(0,\gamma0)>2(R+L+\zeta_0)$ for all $\gamma\in\Gamma\setminus\{1\}$. For $M=\D$ such groups exist by~\cite[Lemma~14.33]{TomQ}, and for $M=\C$ we take a multiple of $\Z^2$. The balls $\gamma B_0(0,R+L+\zeta_0)$ are pairwise disjoint. Let $W:=w\circ\gamma^{-1}$ on $\gamma B_0(0,R+L+\zeta_0)$ and $W:=C_0+1$ elsewhere. As $w=C_0+1$ outside $B_0(0,R+L)$, $W$ is smooth, and it is $\Gamma$-invariant. Put $h_R:=e^{2W}g_0$. Then~(i) holds, and (ii) follows from the bounds on $w$ and~\eqref{eq:Kglue2}, because $h_R$ has curvature at most $0$ outside the balls.

\emph{Simple closed geodesics.} Let $\sigma$ be a simple closed geodesic of $h_R$ of length less than $2\pi+\eps$, and let $\Delta:=\inte\sigma$. By the Gauss--Bonnet theorem $\int_\Delta K_{h_R}\,dA_{h_R}=2\pi$, so $\Delta$ contains points of positive curvature, and after applying an element of $\Gamma$ we may assume that $\Delta$ meets $B_0(0,R+L)$. Since $h_R\ge e^{-2C_0}g_0$, Lemma~\ref{lem:class}(d) shows that $\bar\Delta$ lies in a closed $g_0$-ball of radius $\zeta_0/2$ about a point of $\sigma$. Thus $\bar\Delta\subset B_0(0,R+L+\zeta_0)$, where $W=w$, and the $g_0$-area of $\Delta$ is at most $V_0$. By~\eqref{eq:Kglue2},
\[
\kappa\,|\Delta|_h\ge\int_\Delta K_h^+\,dA_h\ge2\pi-\delta_LV_0,\qquad\text{that is,}\qquad|\Delta|_h\ge\frac{2\pi}\kappa-\tau_L .
\]
On the other hand $h\le h_R$ on $\bar\Delta$, so $L_h(\sigma)<2\pi+\eps$. This contradicts Corollary~\ref{cor:nocurves}, applied to $h$ and $a'=2\pi/\kappa-\tau_L$. Therefore every simple closed geodesic of $h_R$ has length at least $2\pi+\eps$.

\emph{All closed geodesics.} Since $(1-\frac\eps2)^{-1/2}\ge1+\frac\eps4$, we have $2\pi+\eps\le2\pi(1-\frac\eps2)^{-1/2}$. Thus Lemma~\ref{lem:kling} applies to $h_R$ with $1-\frac\eps2$ in place of $\kappa$ and $L=2\pi+\eps$, and gives~(iii).
\end{proof}
\space
\section{Surfaces with a round circle at infinity}\label{sec:circle}

In this section we prove Theorems~\ref{thm:circle} and~\ref{thm:bounds}. The notation for normalized circle realizations is that of \S\ref{sec:circlenormal}.

\subsection{The distance to the plane of the circle}
\begin{proposition}\label{prop:distance}
For every $\bC$ and $\eps\in(0,\frac12]$ there is $b=b(\bC,\eps)<\infty$ such that $v\le\ell\le b$ for every normalized circle realization of every $h\in\cG_\D(\bC,\eps)$.
\end{proposition}

\begin{proof}
Suppose not. By~\ref{N4} there are $h_n\in\cG_\D(\bC,\eps)$ and normalized circle realizations $f_n$ of $h_n$, with support functions $v_n$ and convex sets $\Omega_n$, such that $\sup v_n\to\infty$; the values $\sup v_n=\infty$ are allowed. We construct a limit of these surfaces at points where $v_n$ is almost maximal, and show that it is a point realization of a metric of type $\D$. This contradicts Lemma~\ref{lem:type}.

\emph{Step 1: choice of points.} We regard $w_n:=\log\tanh(v_n/2)<0$ as a function on $P$ through the foot-point map. Let $\eta_n\to0$, $\eta_n>0$. Since $w_n$ is bounded above, \cite[Lemma~14.60]{TomQ} gives points $p_n\in P$ with
\begin{equation}\label{eq:OY}
w_n(p_n)>\sup w_n-2\eta_n,\qquad|dw_n(p_n)|_{g_P}\le\eta_n,\qquad w_n(p)\le w_n(p_n)+\eta_n\,d_P(p,p_n)\quad(p\in P).
\end{equation}
(The point $p_n$ is a maximum of $w_n-\eta_n(1+d_P(\cdot,p')^2)^{1/2}$ for a point $p'$ with $w_n(p')>\sup w_n-\eta_n$.) As $\sup w_n\to0$, we have $w_n(p_n)\to0$, so $s_n:=\cosh v_n(p_n)\to\infty$.

Let $x_n\in\D$ be the parameter whose foot-point is $p_n$. We use the upper half-space model with coordinates $(c,t)$, $c=(c_1,c_2)$. There is an isometry $A_n$ of $\HH^3$ that maps a point of $C$ to $\infty$, $P$ to the vertical plane $\{c_2=s_n\}$, $H^+$ to $\{c_2>s_n\}$ and the tangent plane at $f_n(x_n)$ to $\partial D(0,1)$. Indeed, after an isometry that maps a point of $C$ to $\infty$, $P$ is vertical and the tangent plane is a hemisphere that does not meet $P$. By a similarity we may assume that it is $\partial D(0,1)$ and that $P=\{c_2=s\}$ with $s>1$. The distance between the two planes is $\arcosh s$, so $s=s_n$. We put $\Omega_n':=A_n\Omega_n$ and $z_n:=A_nf_n(x_n)$.

\emph{Step 2: the points $z_n$ converge to $p_0:=(0,0,1)$.} By~\eqref{eq:OY}, $1+|dv_n|^2=(1-|dw_n|^2)^{-1}\to1$ at $x_n$. By~\eqref{eq:lambert}, the distance from $z_n$ to the foot of the common perpendicular on $\partial D(0,1)$ tends to $0$. The common perpendicular of $\partial D(0,1)$ and $\{c_2=s_n\}$ is an arc of the circle about $(0,s_n,0)$ of radius $(s_n^2-1)^{1/2}$ in the plane $\{c_1=0\}$, and its foot on $\partial D(0,1)$ is $(0,s_n^{-1},(1-s_n^{-2})^{1/2})$. This tends to $p_0$.

\emph{Step 3: $\Omega_n'$ avoids large half-balls.} For $c\in\R^2$ let $\rho_n(c):=\operatorname{dist}_E((c,0),\Omega_n')$. This function is $1$-Lipschitz, and $\rho_n(0)=1$ since $\partial D(0,1)$ supports $\Omega_n'$. We claim that for every $R>0$
\begin{equation}\label{eq:rhoge}
\liminf_{n\to\infty}\ \min_{|c|\le R}\rho_n(c)\ge1.
\end{equation}
Let $|c|\le R$. By~\ref{N1}, the closure of $\Omega_n'$ in $\R^2\times[0,\infty)$ meets $\{t=0\}$ only in $\{c_2\ge s_n\}$, at distance at least $s_n-R$ from $(c,0)$. Since $\rho_n(c)\le1+R$, for large $n$ the distance $\rho_n(c)$ is attained at a point of $\Omega_n'$. The hemisphere $\partial D(c,\rho_n(c))$ supports $\Omega_n'$ there, so it is a tangent plane. Let $v_n(c)$ be its distance from $\{c_2=s_n\}$. Then $\cosh v_n(c)=(s_n-c_2)/\rho_n(c)$, and the foot of the common perpendicular on $\{c_2=s_n\}$ is $(c_1,s_n,T_n(c))$ with
\[
T_n(c)=\bigl((s_n-c_2)^2-\rho_n(c)^2\bigr)^{1/2}=\rho_n(c)\sinh v_n(c).
\]
Hence $T_n(c)/s_n\to1$ and $|T_n(c)-T_n(0)|$ is bounded, uniformly in $|c|\le R$. In the metric $(dc_1^2+dt^2)/t^2$ of the plane $\{c_2=s_n\}$ the feet for $c$ and for $0$ have distance at most $C_R/s_n$. The latter is $A_np_n$. By~\eqref{eq:OY},
\[
-\log\tanh\frac{v_n(c)}2\ge-\log\tanh\frac{v_n(0)}2-\frac{C_R\eta_n}{s_n}.
\]
Now $-\log\tanh(v/2)=2\artanh(e^{-v})$, and $e^{-v_n(0)}=(2s_n)^{-1}(1+o(1))$. Thus $\artanh(e^{-v_n(c)})\ge(1-o(1))/(2s_n)$, and therefore $e^{-v_n(c)}\ge(1-o(1))/(2s_n)$. Since $\sinh v\le\frac12e^v$, we get $\rho_n(c)=T_n(c)/\sinh v_n(c)\ge2T_n(c)e^{-v_n(c)}\ge1-o(1)$, uniformly in $|c|\le R$. This is~\eqref{eq:rhoge}.

\emph{Step 4: the limit.} After extraction $\Omega_n'\to\Omega_\infty$, a closed convex set with $p_0\in\Omega_\infty$. Since $\infty\in\partial_\infty\Omega_n'$, the sets $\Omega_n'$ are upward closed, and so is $\Omega_\infty$. By~\eqref{eq:rhoge}, $\Omega_\infty$ does not meet $D(c,r)$ for any $c\in\R^2$ and $r<1$, so $\Omega_\infty\subset\{t\ge1\}$. Hence $\partial_\infty\Omega_\infty=\{\infty\}$.

The outward normal of $\Omega_n'$ at $z_n$ is the plane $\partial D(0,1)$ for all $n$, so Lemma~\ref{lem:recentre} applies to the points $x_n$. We obtain metrics $m_n^*h_n\to g_\infty$ with $g_\infty\in\cB_\D(\bC,\eps)$, and maps $F_n=A_n\circ\hat f_n\circ m_n$ whose $1$-jets at $0$ converge. Since $\Hhat\le1/k_0$ by Theorem~\ref{thm:unif}(a), the integrals of the mean curvatures of $F_n$ are bounded on every ball $B_0(0,R)$, and by Theorem~\ref{thm:cptH} a subsequence of $F_n$ converges in $C^\infty$ on compact subsets of $\D$ to an isometric immersion $F_\infty\colon(\D,g_\infty)\to\dS^3$. The eigenvalues of its shape operator lie in $[k_1^{-1},k_0^{-1}]$. Let $f_\infty\colon\D\to\HH^3$ be its future unit normal. It is an immersion with $\III=g_\infty$ and principal curvatures in $[k_0,k_1]$, and it is the limit of $A_n\circ f_n\circ m_n$ in $C^\infty$ on compact sets; hence $f_\infty(x)\in\Omega_\infty$, and $F_\infty(x)$ is a supporting plane of $\Omega_\infty$ at $f_\infty(x)$. In particular $f_\infty(\D)\subset\partial\Omega_\infty$. The set $\Omega_\infty$ has nonempty interior, since it is not contained in a plane.

\emph{Step 5: $f_\infty$ is a diffeomorphism onto $\partial\Omega_\infty$.} As in the proof of Lemma~\ref{lem:normalpt}(a), $\partial\Omega_\infty$ is homeomorphic to a sphere minus the point $\infty$, that is, to $\R^2$. By invariance of domain, $f_\infty\colon\D\to\partial\Omega_\infty$ is a local homeomorphism, and its image is open. We show that the image is $\partial\Omega_\infty$. Let $z\in\partial\Omega_\infty$. The boundary of a convex set with interior points is locally bi-Lipschitz to $\R^2$, so there is a Lipschitz curve $\alpha\colon[0,1]\to\partial\Omega_\infty$ from $f_\infty(0)$ to $z$. The induced metric $f_\infty^*\I\ge k_1^{-2}g_\infty$ is complete. A lift $\tilde\alpha$ of $\alpha$ through $f_\infty$ with $\tilde\alpha(0)=0$, defined on $[0,\tau)$, has the same length as $\alpha|_{[0,\tau)}$ and so stays in a compact set. Hence $\tilde\alpha(s)$ converges as $s\to\tau$, and the lift extends beyond $\tau$ if $\tau<1$. Therefore $\alpha$ has a lift on $[0,1]$, and $z\in f_\infty(\D)$.

It follows that $\partial\Omega_\infty$ is a smooth surface with positive definite second fundamental form, and $f_\infty$ is a local isometry from the complete surface $(\D,g_\infty)$ onto it with its third fundamental form. Therefore $f_\infty$ is a covering, and since $\partial\Omega_\infty$ is simply connected, it is a diffeomorphism. Thus $f_\infty$ is a normalized point realization of $g_\infty$.

\emph{Step 6: contradiction.} The bounds of Theorem~\ref{thm:unif} on the principal curvatures and on the covariant derivatives of $B^{-1}$ pass to $f_\infty$. Since part~(c) of that theorem was deduced from these bounds, it holds for $f_\infty$. By Corollary~\ref{cor:tilt} the dome radius of $f_\infty$ satisfies $|\nabla\rho|\le\theta_0<1$, and $g_\infty$ is of type $\C$ by Lemma~\ref{lem:type}. But $g_\infty\in\cB_\D(\bC,\eps)$ is conformal to $h_0$, a contradiction.
\end{proof}

\subsection{Limits of circle realizations}
\begin{proposition}\label{prop:limit}
Let $h$ be a complete metric on $\D$ with $K_h\le1-\eps_0$ for some $\eps_0>0$, let $R_n\to\infty$, and let $h_n$ be complete metrics on $\D$ with $h_n=h$ on the $h$-ball of radius $R_n$ about $0$. Suppose that each $h_n$ has a normalized circle realization $f_n$ and that $a\le v_n\le\ell_n\le b$ for constants $0<a\le b$ independent of $n$. Then $h$ has a normalized circle realization $f$ with $a\le v\le\ell\le b$.
\end{proposition}

\begin{proof}
Let $\Omega_n$ and $\varphi_n$ be the convex set and the foot-point map of $f_n$. By~\eqref{eq:lambert}, $|dv_n|_{h_n}\le C_1:=(\sinh^2b/\sinh^2a-1)^{1/2}$. After composing $f_n$ with isometries that preserve $P$ and $H^+$ we may assume that $\varphi_n(0)=p_*$ is independent of $n$. By~\cite[Proposition~14.39]{TomQ}, under these conditions a subsequence of $\hat f_n$ converges in $C^\infty$ on compact sets to a spacelike isometric immersion $\hat f\colon(\D,h)\to\dS^3$ with positive definite shape operator. Let $f$ be the future unit normal of $\hat f$. Then $f_n\to f$ in $C^\infty$ on compact sets, $f$ is an immersion with unit normal $\hat f$, $\III_f=h$ and $\II_f>0$.

\emph{The foot-point maps.} By~\eqref{eq:foot}, $\varphi_n$ satisfies
\[
\frac{h_n}{\sinh^2b}\le\varphi_n^*g_P\le(1+C_1^2)\frac{h_n}{\sinh^2a}.
\]
Since $\varphi_n$ is a diffeomorphism onto $P$ and $h_n$ is complete, it is bi-Lipschitz with constants independent of $n$, and for two given points their $h_n$-distance equals their $h$-distance for large $n$. After extraction $\varphi_n\to\varphi$ and $v_n\to v$ locally uniformly, and $\varphi\colon(\D,h)\to P$ is bi-Lipschitz onto its image. The image is closed because $h$ is complete, and open by invariance of domain, so $\varphi$ is a homeomorphism onto $P$. Also $\hat f(x)=y(\varphi(x),v(x))$ and $a\le v\le b$.

\emph{The limit set.} After extraction $\Omega_n\to\Omega$, and $N_a\subset\Omega\subset N_b$. The second inclusion follows from~\ref{N4}. For the first one, note that $N_a$ is contained in every half-space $H_{y(p,t)}$ with $t\ge a$, and use~\ref{N3}. For $x\in\D$ we have $f(x)=\lim f_n(x)\in\Omega$, and $\hat f(x)=\lim\hat f_n(x)$ is a supporting plane of $\Omega$ at $f(x)$; hence $f(\D)\subset\partial\Omega$. Since $\bar H^+\subset\inte\Omega$ and $\Omega\subset N_b$, each geodesic ray $\gamma_p([0,\infty))$, $p\in P$, meets $\partial\Omega$ in exactly one point $\gamma_p(s(p))$, by convexity, and $s\le b$. The function $s$ is continuous, because $\Omega$ is closed and $\inte\Omega$ is open. Therefore $\partial\Omega$ is homeomorphic to $P$; in particular it is a connected surface.

\emph{$f$ is an embedding onto $\partial\Omega$.} By invariance of domain, $f$ maps small discs onto open subsets of $\partial\Omega$, so near $f(x)$ the surface $\partial\Omega$ is smooth, and $\hat f(x)$ is the only supporting plane of $\Omega$ at $f(x)$. If $f(x)=f(x')$, then $\hat f(x)=\hat f(x')$, so $\varphi(x)=\varphi(x')$ and $x=x'$. Next, let $f(x_k)\to z\in\partial\Omega$. By~\eqref{eq:lambert}, $f_n(x_k)$ lies within distance $\arcosh(\sinh b/\sinh a)$ of a point at distance $v_n(x_k)\le b$ from $\varphi_n(x_k)$, so the distance from $f(x_k)$ to $\varphi(x_k)$ is bounded, $\varphi(x_k)$ stays in a compact set, and so does $x_k$. Hence $z\in f(\D)$. Therefore $f(\D)$ is open and closed in $\partial\Omega$, and $f$ is a diffeomorphism onto $\partial\Omega$. Thus $\partial\Omega$ is a strictly convex smooth surface.

\emph{The ideal boundary.} The surface $\partial\Omega$ lies within distance $b$ of $P$, so $\partial_\infty(\partial\Omega)\subset C$. If $p_k\in P$ converges to a point of $C$, then $\gamma_{p_k}(s(p_k))$ converges to the same point. Therefore $\partial_\infty f(\D)=C$, and $f$ is a circle realization of $h$. It is normalized because $\Omega\supset\bar H^+$. The inequalities $a\le v\le\ell\le b$ pass to the limit.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:circle} and~\ref{thm:bounds}}
\begin{proof}[Proof of Theorem~\ref{thm:bounds}]
The bounds on the principal curvatures and on the derivatives of $B^{-1}$ are Theorem~\ref{thm:unif}. After an isometry of $\HH^3$ the realization is normalized, and the bound on the distance is Proposition~\ref{prop:distance}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:circle}]
Let $h=e^{2u}h_0$ be as in the theorem. We may decrease $\eps$, so we assume that $\eps\le\frac12$. Then $h\in\cG_\D(\bC,\eps)$ for some $\bC$.

\emph{Uniqueness.} By Theorem~\ref{thm:bounds} every circle realization of $h$ lies within bounded distance of the plane bounded by its ideal circle. Since $h$ is complete with curvature bounded below by Lemma~\ref{lem:class}(c), any two circle realizations of $h$ are congruent by Theorem~\ref{thm:uniqbd}.

\emph{Existence.} For $R_n\to\infty$ let $h_n:=h_{R_n}$ be the metrics of Proposition~\ref{prop:approx}. They are invariant under torsion-free cocompact Fuchsian groups, their curvature is less than $1$, and their closed geodesics are longer than $2\pi$. By Proposition~\ref{prop:fuchs} they have normalized circle realizations $f_n$. Since $h_n\in\cG_\D(\bC',\frac\eps2)$, Proposition~\ref{prop:distance} gives a constant $b$ with $v_n\le\ell_n\le b$ for all $n$, and Proposition~\ref{prop:lower} and Lemma~\ref{lem:class}(c) give $v_n\ge a:=a(1/K_{\bC'})$. By Lemma~\ref{lem:class}(c), the $h$-ball of radius $e^{-C_0}R_n$ about $0$ is contained in $B_0(0,R_n)$, where $h_n=h$. Thus Proposition~\ref{prop:limit} applies and gives a circle realization of $h$.

\emph{Further properties.} Let $f$ be a circle realization of $h$. By~\ref{N1}, $\partial_\infty\Omega$ is a closed round disc. The surface $f(\D)=\partial\Omega$ is closed in $\HH^3$, so its induced metric is complete. The last statement is part of Theorem~\ref{thm:bounds}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:nonpos}]
By the Cartan--Hadamard theorem the exponential maps of $h$ are diffeomorphisms, so $h$ has no closed geodesics. Hence Theorem~\ref{thm:circle} applies with $\eps=\frac12$.
\end{proof}

\begin{remark}
The assumption of bounded derivatives, which includes a bound for $u$, cannot be omitted from the last statement of Theorem~\ref{thm:circle}. There are surfaces $f(\D)$ with $\partial_\infty f(\D)$ a circle and complete third fundamental form of curvature in $[-1/\eps,0]$ that are not within bounded distance of the plane of the circle~\cite[Remark~14.69]{TomQ}. In these examples $u$ itself is unbounded. We do not know whether a bound for $u$ alone is sufficient.
\end{remark}
\space
\section{One ideal point: existence}\label{sec:flat}

\begin{lemma}\label{lem:periodic}
Let $h_R$ be a metric on $\C$ as in Proposition~\ref{prop:approx}. Then $h_R$ has a normalized point realization.
\end{lemma}

\begin{proof}
Let $\Gamma$ be the lattice of translations that preserves $h_R$. The curvature of $h_R$ is less than $1$. A contractible closed geodesic of the torus $\C/\Gamma$ lifts to a closed geodesic of $(\C,h_R)$, so it is longer than $2\pi$. By Proposition~\ref{prop:cusp} there are a cusp $G$ with lattice $\Lambda$ and smooth strictly convex boundary, and an isometry from $(\C/\Gamma,h_R)$ onto $(\partial G/\Lambda,\III)$. The surface $\partial G$ is a graph over the horizontal plane: since $G$ is closed, convex, upward closed and $\Lambda$-invariant, its projection to the horizontal plane is convex and $\Lambda$-invariant, hence the whole plane. Therefore $\partial G$ is simply connected, and the isometry lifts to an embedding $f_R\colon\C\to\HH^3$ with image $\partial G$ and $f_R^*\III=h_R$. As $G\subset\{t\ge m\}$ for some $m>0$, $\partial_\infty(\partial G)=\{\infty\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:point}]
The bounds are Theorem~\ref{thm:unif}. We prove existence. Let $h\in\cG_\C(\bC,\eps)$, let $R_n\to\infty$, and let $f_n$ be the normalized point realizations of $h_n:=h_{R_n}$ given by Lemma~\ref{lem:periodic}. Let $r_n$ be the dome function of $f_n$, and $c_n:=\cen_n\circ f_n\colon\C\to\R^2$ the diffeomorphism that maps a parameter to the centre of the tangent plane. After composing $f_n$ with an element of $\Stab(\infty)$ we may assume that $r_n(0)=0$ and $c_n(0)=0$. Since $h_n\in\cG_\C(\bC',\frac\eps2)$, the bounds of Theorem~\ref{thm:unif} and Corollary~\ref{cor:tilt} hold for all $f_n$ with constants independent of $n$.

\emph{Compactness.} By Corollary~\ref{cor:tilt} and Lemma~\ref{lem:dome}(ii), $|dr_n|_{h_n}\le C_1:=\theta_0(1-\theta_0^2)^{-1/2}$. By Lemma~\ref{lem:dome}(ii) and~\eqref{eq:polar},
\begin{equation}\label{eq:Hessr}
\Hess_{h_n}r_n=h_n+dr_n\otimes dr_n-\bigl(1+|dr_n|^2_{h_n}\bigr)^{1/2}\,h_n(B_n^{-1}\cdot,\cdot),
\end{equation}
where $B_n$ is the shape operator of $f_n$. The right-hand side is bounded. All covariant derivatives of $B_n^{-1}$ are bounded, and the metrics $h_n$ have uniformly bounded derivatives, so by induction~\eqref{eq:Hessr} gives bounds for all derivatives of $r_n$ on compact sets. The maps $c_n$ are isometries from $\hat g_n:=e^{2r_n}(h_n+dr_n\otimes dr_n)$ onto the Euclidean plane, so their second derivatives are given by the first derivatives and the Christoffel symbols of $\hat g_n$, and all their derivatives are bounded on compact sets as well. After extraction $r_n\to r$ and $c_n\to c$ in $C^\infty$ on compact sets.

\emph{The limit.} On every compact set $h_n=h$ for large $n$, so $r$ satisfies the equation in~\eqref{eq:dome}, and by~\eqref{eq:Hessr} and Theorem~\ref{thm:unif},
\[
\Cr=\lim_{n\to\infty}\bigl(1+|dr_n|^2\bigr)^{1/2}h(B_n^{-1}\cdot,\cdot)\ge k_1^{-1}h>0 .
\]
Moreover $|dr|_h\le C_1$, and $c$ is a local isometry from $\hat g:=e^{2r}(h+dr\otimes dr)$ to the Euclidean plane. The maps $c_n$ are injective, so $c$ is injective by Lemma~\ref{lem:inj}. Since $h$ is of type $\C$, Proposition~\ref{prop:complete} shows that $\hat g$ is complete. By Lemma~\ref{lem:fromsol}, $r$ is the dome function of a point realization of $h$.

\emph{The image of every point realization.} Let $f$ be any normalized point realization of $h$, with dome function $r_f$. By Corollary~\ref{cor:tilt}, $|dr_f|_h\le C_1$. Lemma~\ref{lem:fromsol} gives a point realization with dome function $r_f$ whose image is a graph over the whole horizontal plane. By Lemma~\ref{lem:liouville} it differs from $f$ by an element of $\Stab(\infty)$, which maps such graphs to such graphs.
\end{proof}

The type of $h$ enters through Proposition~\ref{prop:complete}. Without it the maps $c_n$ could converge to a map onto a proper subset of the plane.
\space
\section{Quadratic curvature decay: uniqueness}\label{sec:decay}

In this section $h=e^{2u}|dz|^2$ is a metric on $\C$ that satisfies the hypotheses of Theorem~\ref{thm:decay}. We write $|\nabla^ku|\le C_k$. Below, $C$ denotes constants that depend only on $h$, and which may change from line to line. Gradients, Laplacians and second derivatives without index are Euclidean.

\subsection{The class of $h$, and bounds for $u$}
\begin{lemma}\label{lem:inclass}
There is $\eps\in(0,\frac12]$ with $h\in\cG_\C(\bC,\eps)$. Hence $h$ has a point realization, and the bounds of Theorem~\ref{thm:unif} and Corollary~\ref{cor:tilt} hold for all point realizations of $h$.
\end{lemma}

\begin{proof}
Since $K_h<1$ is continuous and $K_h\to0$ at infinity, $K_h\le1-\eps_1$ for some $\eps_1>0$. Let $\sigma$ be a closed geodesic of length at most $2\pi+1$. By Lemma~\ref{lem:loop} it contains a loop that bounds a disc $\Delta$ with $\int_\Delta K_h\,dA_h>\pi$. By Lemma~\ref{lem:class}(d), $\Delta$ is contained in a Euclidean disc of radius $R_1:=e^{C_0}(2\pi+1)$ about any point of $\sigma$. If $\sigma$ contains a point $z$ with $|z|=R>R_1$, then by~\eqref{eq:Q}
\[
\int_\Delta|K_h|\,dA_h\le C_K(1+R-R_1)^{-2}e^{2C_0}\pi R_1^2,
\]
which is less than $\pi$ if $R$ is large. Therefore all closed geodesics of length at most $2\pi+1$ lie in a fixed compact set. By the Arzel\`a--Ascoli theorem, and since the injectivity radius is bounded below on compact sets, the infimum of the lengths of these geodesics is attained if there are any. Thus all closed geodesics of $h$ have length at least $2\pi+\eps_2$ for some $\eps_2>0$. We take $\eps:=\min(\eps_1,\eps_2,\frac12)$ and apply Theorem~\ref{thm:point}.
\end{proof}

\begin{lemma}\label{lem:gradu}
We have $|\nabla u(z)|\le C(1+|z|)^{-1}$.
\end{lemma}

\begin{proof}
By~\eqref{eq:confK}, $|\Delta u|=e^{2u}|K_h|\le C(1+|z|)^{-2}$. For $|z|\ge2$ the interior gradient estimate for Poisson's equation~\cite{GT} on the disc $B(z,|z|/2)$, applied to $u-u(z)$, gives
$|\nabla u(z)|\le C\bigl(|z|^{-1}\sup|u-u(z)|+|z|\sup|\Delta u|\bigr)\le C|z|^{-1}$.
\end{proof}

From now on let $f$ be a normalized point realization of $h$ with dome function $r$, let $c:=\cen\circ f\colon\C\to\R^2$, and $\mu:=1+|dr|_h^2$. By Lemma~\ref{lem:inclass}, $|dr|_h$ and $\mu$ are bounded, and the eigenvalues of $B$ relative to $\I$ lie in $[k_0,k_1]$.

\subsection{Three properties of the dome function}
\begin{lemma}\label{lem:bmo}
The map $c$ is quasiconformal, its Jacobian is $J_c=e^{2r+2u}\mu^{1/2}$, and $r$ has bounded mean oscillation on $\C$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:dome}(i), $c^*|dc|^2=e^{2r}(h+dr\otimes dr)$. Its eigenvalues relative to $e^{2r+2u}|dz|^2$ are $1$ and $\mu$, so $c$ is a quasiconformal homeomorphism of $\C$ onto $\R^2$ with the stated Jacobian. By a theorem of Reimann~\cite[Theorem~1]{Reimann74}, $\log J_c$ has bounded mean oscillation. Since $u$ and $\log\mu$ are bounded, so has $r=\frac12\log J_c-u-\frac14\log\mu$.
\end{proof}

\begin{lemma}\label{lem:linear}
The function $r$ satisfies a linear equation
\begin{equation}\label{eq:linear}
\hat a^{ij}\partial_{ij}r+\hat b^k\partial_kr=\hat f
\end{equation}
on $\C$, where $\hat a$ is symmetric with eigenvalues in a fixed interval $[\lambda_1,\lambda_2]\subset(0,\infty)$, $|\hat f|\le C|K_h|$, and
\[
|\hat a-I|\le C\bigl(|\nabla r|^2+|D^2r|+|\nabla u||\nabla r|\bigr),\qquad|\hat b|\le C|\hat a-I|\,|\nabla u| .
\]
\end{lemma}

\begin{proof}
For $t\in[0,1]$ let $T_t:=h+dr\otimes dr-t\Hess_hr=(1-t)(h+dr\otimes dr)+t\,\Cr$. By Lemma~\ref{lem:dome}(ii), $\Cr=\mu^{1/2}h(B^{-1}\cdot,\cdot)$, so $T_t$ lies between two constant positive multiples of $h$. By~\eqref{eq:dome},
\[
\log(1-K_h)=\log\det\nolimits_hT_1-\log\det\nolimits_hT_0=-\langle a_h,\Hess_hr\rangle,\qquad a_h:=\int_0^1T_t^{-1}\,dt .
\]
In the coordinate $z$, $\Hess_hr=D^2r-\Gamma\cdot\nabla r$, where $\Gamma^k_{ij}=\delta_{ik}u_j+\delta_{jk}u_i-\delta_{ij}u_k$ are the Christoffel symbols of $h$. Multiplying by $e^{2u}$ we get~\eqref{eq:linear} with $\hat a=e^{2u}a_h$, $\hat b^k=-\hat a^{ij}\Gamma^k_{ij}$ and $\hat f=-e^{2u}\log(1-K_h)$. Since $K_h\le1-\eps$ and $K_h$ is bounded, $|\hat f|\le C|K_h|$. The formula
\[
T_t=e^{2u}\bigl(I+e^{-2u}(\nabla r\otimes\nabla r-t(D^2r-\Gamma\cdot\nabla r))\bigr)
\]
gives the estimate for $\hat a-I$. Since $\sum_i\Gamma^k_{ii}=0$, $\hat b^k=-(\hat a-I)^{ij}\Gamma^k_{ij}$.
\end{proof}

\begin{lemma}\label{lem:absorb}
The function $v:=r+u$ (not to be confused with the support function of \S\ref{sec:circlenormal}) satisfies
\begin{equation}\label{eq:absorb}
\Delta v=\frac{e^{2u}}\mu\Bigl(\Hess_hr(\nabla_hr,\nabla_hr)+\det\nolimits_h\Hess_hr\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
In an $h$-orthonormal frame let $p=\nabla_hr$ and $H=\Hess_hr$. Since $\adj(I+pp^T)=\mu I-pp^T$,
\[
\det(I+pp^T-H)=\mu-\tr\bigl((\mu I-pp^T)H\bigr)+\det H=\mu(1-\tr H)+H(p,p)+\det H .
\]
Therefore the equation in~\eqref{eq:dome} is equivalent to $\Delta_hr=K_h+\mu^{-1}(H(p,p)+\det H)$. Moreover $\Delta r=e^{2u}\Delta_hr$ and $\Delta u=-e^{2u}K_h$.
\end{proof}

Thus the curvature $K_h$ enters the equation for $v$ only through $u$, which is bounded. What remains is quadratic in the derivatives of $r$.

\subsection{Decay of the derivatives}
\begin{proposition}\label{prop:scale}
There is $R_0$ such that $|\nabla r(z)|\le C|z|^{-1}$ and $|D^2r(z)|\le C|z|^{-7/5}$ for $|z|\ge R_0$.
\end{proposition}

\begin{proof}
Let $|x|\ge8$, $R:=|x|/4$, and write $B_s:=B(x,s)$. On $B_{2R}$ we have $|z|\ge2R$, so by Lemmas~\ref{lem:gradu} and~\ref{lem:linear} and~\eqref{eq:Q},
\begin{equation}\label{eq:scaleinv}
R\,|\hat b|\le C\quad\text{on }B_{2R},\qquad R\,\|\hat f\|_{L^2(B_{2R})}\le C .
\end{equation}
These quantities are invariant under the scaling $z=x+R\zeta$ of~\eqref{eq:linear}.

\emph{Step 1: bounded oscillation.} Let $m$ be the mean value of $r$ on $B_{2R}$. The local maximum principle for strong solutions of linear equations with bounded measurable coefficients~\cite{GT}, applied to $\pm(r-m)$ after scaling, gives
\[
\sup_{B_R}|r-m|\le C\Bigl(R^{-2}\int_{B_{2R}}|r-m|\,dA+R\,\|\hat f\|_{L^2(B_{2R})}\Bigr).
\]
The constant depends only on $\lambda_1$, $\lambda_2$ and the bound for $R|\hat b|$. By Lemma~\ref{lem:bmo} the right-hand side is bounded, so $\osc_{B_R}r\le C$.

\emph{Step 2: H\"older estimate.} The Krylov--Safonov estimate~\cite{GT} on $B(y,R/2)$, $y\in B_{R/2}$, gives a constant $\alpha\in(0,1)$ that does not depend on $x$ with
\begin{equation}\label{eq:KS}
\osc_{B(y,s)}r\le C(s/R)^\alpha\qquad\text{for }0<s\le R/2 .
\end{equation}

\emph{Step 3: a first rate.} As in~\eqref{eq:Hessr}, $D^2r=h+dr\otimes dr-\mu^{1/2}h(B^{-1}\cdot,\cdot)+\Gamma\cdot\nabla r$. All terms are bounded. Differentiating, and using that $\nabla_h(B^{-1})$, $\nabla u$ and $D^2u$ are bounded, we see that $D^3r$ is bounded. Taylor's formula on $B(y,s)$, $y\in B_{R/2}$, and~\eqref{eq:KS} give
\[
|\nabla r(y)|\le C\bigl(s^{\alpha-1}R^{-\alpha}+s\bigr),\qquad|D^2r(y)|\le C\bigl(s^{\alpha-2}R^{-\alpha}+s\bigr)\qquad(0<s\le1).
\]
With $s=R^{-\alpha/(2-\alpha)}$ and $s=R^{-\alpha/(3-\alpha)}$ we obtain some $\alpha_1>0$ with $|\nabla r|+|D^2r|\le CR^{-\alpha_1}$ on $B_{R/2}$. By Lemma~\ref{lem:linear},
\begin{equation}\label{eq:theta}
\theta(R):=\sup_{B_{R/2}}|\hat a-I|\longrightarrow0\qquad(|x|\to\infty).
\end{equation}

\emph{Step 4: $W^{2,p}$-estimates.} Let $\hat r(\zeta):=r(x+\frac R2\zeta)-r(x)$ on the unit disc $B'_1$ about $0$, and write $B'_s$ for the concentric discs. By Step~1, $|\hat r|\le C$. Equation~\eqref{eq:linear} becomes
\[
\Delta\hat r=\hat F-\hat\beta\cdot\nabla\hat r+(I-\hat A):D^2\hat r,\qquad|\hat F|\le C,\quad|\hat\beta|\le C,\quad|I-\hat A|\le\theta(R).
\]
Fix $p=8$. We apply the Calder\'on--Zygmund estimate for the Laplacian to $\xi\hat r$, where $\xi$ is a cutoff function between $B'_\varsigma$ and $B'_{\varsigma'}$, $\frac12\le\varsigma<\varsigma'\le1$. By~\eqref{eq:theta}, for $|x|\ge R_0$ the term with $I-\hat A$ is absorbed on the left. The first-order terms are treated by the interpolation inequality
\[
\|\nabla\hat r\|_{L^p(B'_{\varsigma'})}\le\tau(\varsigma'-\varsigma)\|D^2\hat r\|_{L^p(B'_{\varsigma'})}+C_\tau(\varsigma'-\varsigma)^{-1}\sup|\hat r| ,
\]
with small $\tau$, and the usual iteration over concentric discs~\cite{GT} gives $\|D^2\hat r\|_{L^p(B'_{1/2})}\le C$. By Morrey's inequality $|\nabla\hat r(0)|\le C$. Hence $|\nabla r(x)|\le CR^{-1}$. In the original scale the estimate for the second derivatives says that the $L^p$-mean of $|D^2r|$ over $B_{R/4}$ is at most $CR^{-2}$. Since $D^3r$ is bounded, for $0<s\le R/4$
\[
|D^2r(x)|\le\Bigl(\frac1{\pi s^2}\int_{B_s}|D^2r|^p\Bigr)^{1/p}+Cs\le C\Bigl(\frac Rs\Bigr)^{2/p}R^{-2}+Cs .
\]
With $p=8$ and $s=R^{-7/5}$ both terms are at most $CR^{-7/5}$.
\end{proof}

\subsection{The limit at infinity}
\begin{proposition}\label{prop:expansion}
There is $b_0\in\R$ such that $r(z)+u(z)=b_0+O(|z|^{-\eta})$ as $z\to\infty$, for every $\eta<\frac45$.
\end{proposition}

\begin{proof}
\emph{Step 1: a logarithmic expansion.} Let $q:=\Delta v$ with $v=r+u$. By Lemma~\ref{lem:gradu} and Proposition~\ref{prop:scale}, $|\Hess_hr|\le C(|D^2r|+|\nabla u||\nabla r|)\le C|z|^{-7/5}$ for large $|z|$; hence by~\eqref{eq:absorb}
\[
|q|\le C\bigl(|z|^{-7/5}|z|^{-2}+|z|^{-14/5}\bigr)\le C|z|^{-2-4/5},\qquad|\nabla v|\le C|z|^{-1}.
\]
Let $N(z):=\frac1{2\pi}\int_\C\log|z-w|\,q(w)\,dA(w)$. Then $\Delta N=q$, and splitting the integral at $|w|=|z|/2$ and $|w|=2|z|$ gives
\[
N(z)=\frac{\log|z|}{2\pi}\int_\C q\,dA+O\bigl(|z|^{-4/5}\log|z|\bigr),\qquad|\nabla N(z)|\le C|z|^{-1}.
\]
The function $v-N$ is harmonic on $\C$, and its gradient tends to $0$ at infinity, so it is constant, and
\begin{equation}\label{eq:logexp}
v(z)=A\log|z|+b_0+O(|z|^{-\eta})\quad\text{for every }\eta<\tfrac45,\qquad A=\frac1{2\pi}\int_\C q\,dA .
\end{equation}

\emph{Step 2: the growth of $c$.} By Lemma~\ref{lem:bmo}, $J_c=e^{2v}\mu^{1/2}$, so $C^{-1}|z|^{2A}\le J_c\le C|z|^{2A}$ for large $|z|$, and $|Dc|\le C|z|^A$ because $c$ is quasiconformal. The dilatation of $c$ at $z$ is $\mu(z)^{1/2}=1+O(|z|^{-2})$. Let $M(R):=\max_{|z|=R}|c(z)|$. We claim that
\begin{equation}\label{eq:growth}
\lim_{R\to\infty}\frac{\log M(R)}{\log R}=1 .
\end{equation}
We may assume that $c(0)=0$. The map $\zeta\mapsto1/c(1/\zeta)$ extends to a quasiconformal homeomorphism of $\C$ that fixes $0$, and its dilatation on $\{|\zeta|<\delta\}$ is at most $K_\delta$ with $K_\delta\to1$ as $\delta\to0$. Near $0$, a $K$-quasiconformal map that fixes $0$ satisfies a H\"older estimate with exponent $1/K$ at $0$, and so does its inverse~\cite{Ahlfors66,LV73}. Therefore for every $\delta$, $C_\delta^{-1}|z|^{1/K_\delta}\le|c(z)|\le C_\delta|z|^{K_\delta}$ for large $|z|$. This proves~\eqref{eq:growth}.

\emph{Step 3: $A=0$.} If $A<-1$, integration of $|Dc|\le C|z|^A$ along rays shows that $c$ is bounded, which contradicts surjectivity. If $A=-1$, it gives $M(R)\le C\log R$ for large $R$, which contradicts~\eqref{eq:growth}. Thus $A>-1$, and integration gives $M(R)\le CR^{A+1}$. On the other hand the disc $\{|z|\le R\}$ is mapped into the disc of radius $M(R)$ about $0$, so
\[
\pi M(R)^2\ge\int_{|z|\le R}J_c\,dA\ge C^{-1}R^{2A+2}
\]
for large $R$. Hence $\log M(R)/\log R\to A+1$, and $A=0$ by~\eqref{eq:growth}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:decay}]
Existence is Lemma~\ref{lem:inclass}. Let $f_1,f_2$ be point realizations of $h$. After isometries we assume that both are normalized. By Proposition~\ref{prop:expansion} their dome functions $r_1,r_2$ satisfy $r_i+u\to b_i$ at infinity, so $r_1-r_2\to b_1-b_2$, and $f_1$, $f_2$ are congruent by Corollary~\ref{cor:limit}.
\end{proof}

\begin{example}\label{ex:log}
Let $\chi_1$ be a smooth function on $[0,\infty)$ that vanishes near $0$ and equals $1$ on $[2,\infty)$, and let $u:=a\,\chi_1(|z|)\sin(\log|z|)$ with a constant $a>0$. The derivatives of $u$ are bounded, and $K_h=ae^{-2u}|z|^{-2}\sin(\log|z|)$ for $|z|\ge2$; hence~\eqref{eq:Q} holds, $K_h$ is not integrable, and $u$ has no limit at infinity. If $a$ is small, then $K_h<1$, and there are no closed geodesics of length at most $2\pi$: by Lemmas~\ref{lem:loop} and~\ref{lem:class}(d), a closed geodesic of length $L$ contains a loop that bounds a disc $\Delta$ of $h$-area at most $CL^2$ with $\pi<\int_\Delta K_h\,dA_h\le CaL^2$. Thus Theorem~\ref{thm:decay} applies. By Proposition~\ref{prop:expansion} the dome function $r$ is asymptotic to $b_0-u$, and it oscillates as well.
\end{example}

Condition~\eqref{eq:Q} is used through~\eqref{eq:scaleinv}: at the scale $R=|x|/4$ the right-hand side and the drift of~\eqref{eq:linear} are bounded. For metrics in $\cG_\C(\bC,\eps)$ without decay, $r$ still has bounded mean oscillation, but the drift is not controlled at large scales.
\space
\section{Two metrics with a one-parameter group of isometries}\label{sec:negative}

In this section we prove Theorem~\ref{thm:negative}. The metrics $h_*$ and $h_\C$ have a one-parameter group of isometries, and the surfaces that they would determine cannot be invariant.

\subsection{Uniqueness and symmetry}
That uniqueness implies symmetry is well known. We need the following precise form. Let $M$ be a surface diffeomorphic to $\R^2$ with a metric $h$, let $G$ be one of the groups $\R$ and $S^1$, written additively, and let $\tau$ be a continuous effective action of $G$ on $M$ by isometries of $h$.

\begin{lemma}\label{lem:symmetry}
Let $f$ be a circle realization of $h$, or a point realization of $h$, and let
\[
A:=\{a\in G:\ f\circ\tau_a\text{ is congruent to }f\}.
\]
Then $A$ is a closed subgroup of $G$, and there is a continuous injective homomorphism $a\mapsto g_a$ from $A$ to $\Isom(\HH^3)$ with $f\circ\tau_a=g_a\circ f$. All maps $f\circ\tau_a$, $a\in G$, are realizations of $h$ of the same kind with the same image, and $f\circ\tau_a$ and $f\circ\tau_b$ are congruent if and only if $a-b\in A$.

In particular, if $f$ is the only realization of $h$ of its kind up to congruence, then $A=G$. If $h$ has no realization of this kind with $A=G$, then every such realization belongs to a family of pairwise non-congruent realizations with the same image that is parametrized by the one-dimensional group $G/A$.
\end{lemma}

\begin{proof}
Isometries of $h$ are smooth~\cite{MS39}, and $(f\circ\tau_a)^*\III=\tau_a^*h=h$, so $f\circ\tau_a$ is a realization with the same image. Let $S$ be the image of $f$. Since $S$ is strictly convex, it is not contained in a plane, and it contains four points that do not lie in a plane. An isometry of $\HH^3$ that fixes these points is the identity, so for $a\in A$ the isometry $g_a$ with $f\circ\tau_a=g_a\circ f$ is unique. It follows that $A$ is a subgroup and that $a\mapsto g_a$ is a homomorphism. If $g_a=\id$, then $\tau_a=\id$ because $f$ is injective, and $a=0$ because the action is effective. Let $a_n\in A$ converge to $a\in G$. Then $g_{a_n}(f(x))=f(\tau_{a_n}(x))\to f(\tau_a(x))$ for every $x\in M$. As $\Isom(\HH^3)$ acts properly on $\HH^3$, a subsequence of $g_{a_n}$ converges to some $g$ with $g\circ f=f\circ\tau_a$. It follows that $a\in A$ and $g=g_a$, and by uniqueness of $g_a$ the whole sequence converges to $g_a$. Finally $f\circ\tau_a=g\circ f\circ\tau_b$ is equivalent to $f\circ\tau_{a-b}=g\circ f$. The remaining statements follow; a proper closed subgroup of $G$ is discrete.
\end{proof}

\subsection{A rotationally symmetric metric on the plane}
Let $h=d\sigma^2+m(\sigma)^2d\vartheta^2$ be a smooth metric on $\R^2$ in polar coordinates about a point $o=\{\sigma=0\}$. The rotations $\vartheta\mapsto\vartheta+a$ are isometries. Rotationally symmetric surfaces in spaces of constant curvature are classified in~\cite{dCD83}. We only need the following necessary condition.

\begin{proposition}\label{prop:rotation}
Suppose that $h$ has a point realization $f$ and that $f\circ\tau_a=g_a\circ f$ for all rotations $\tau_a$, where $a\mapsto g_a$ is a continuous injective homomorphism from $S^1$ to $\Isom(\HH^3)$. Then $\liminf_{\sigma\to\infty}m(\sigma)\ge1$.
\end{proposition}

\begin{proof}
We may assume that $f$ is normalized. The compact group $\{g_a\}$ preserves $S=f(\R^2)$, so it fixes $\infty$. It also has a fixed point in $\HH^3$, by Cartan's theorem, so it fixes a vertical geodesic pointwise, and after a horizontal translation this is the geodesic $\{x=0\}$. Then $g_a(x,t)=(U_ax,t)$, where $a\mapsto U_a$ is a continuous injective homomorphism from $S^1$ to $\SO(2)$, hence an isomorphism.

Let $\cen$ and $\rho$ be as in Lemma~\ref{lem:normalpt} and $c:=\cen\circ f$, a diffeomorphism from $\R^2$ onto $\R^2$. Since $g_a$ maps $\partial D(c,\rho)$ to $\partial D(U_ac,\rho)$, we have $c\circ\tau_a=U_a\circ c$ and $\rho\circ U_a=\rho$. Hence $c(o)=0$, and $c$ maps the circle $\{\sigma=\text{const}\}$ onto the circle of radius $R(\sigma):=|c(\sigma,\vartheta)|$ about $0$. The function $R$ is continuous with $R(0)=0$, and it is a bijection of $[0,\infty)$ because $c$ is bijective, so $R(\sigma)\to\infty$ as $\sigma\to\infty$. We write $\rho(R)$ for the value of $\rho$ on the circle of radius $R$. By Lemma~\ref{lem:normalpt}(c) the length of this circle for the third fundamental form is $2\pi R/\rho(R)$, and this is the $h$-length $2\pi m(\sigma)$ of the circle in the parameter domain. Since $|\nabla\rho|<1$,
\[
m(\sigma)=\frac{R(\sigma)}{\rho(R(\sigma))}\ge\frac{R(\sigma)}{\rho(0)+R(\sigma)}\longrightarrow1.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:negative}\textup{(b)}]
Let $h_\C:=d\sigma^2+m(\sigma)^2d\vartheta^2$ with
\[
m(\sigma):=\tfrac12\tanh\tfrac\sigma5+\tfrac9{10}\,\sigma\,\sech\tfrac\sigma4 .
\]
The function $m$ is odd and smooth, it is positive for $\sigma>0$, and $m'(0)=1$, so $h_\C$ is a smooth metric on $\R^2$. It is complete, since $\sigma$ is the distance to $o$. Moreover $m(\sigma)\to\frac12$ as $\sigma\to\infty$, so $\int_1^\infty d\sigma/m=\infty$, and
\begin{equation}\label{eq:confcoord}
z=\exp\Bigl(\int_1^\sigma\frac{ds}{m(s)}+i\vartheta\Bigr)
\end{equation}
defines a conformal diffeomorphism from $(\R^2,h_\C)$ onto $\C$. By Proposition~\ref{prop:rotation} and Lemma~\ref{lem:symmetry}, no point realization of $h_\C$ is unique up to congruence, and the last statement of the theorem holds. It remains to check the curvature and the closed geodesics.

\emph{Curvature.} With $y:=\sigma/4$ we have $\frac9{10}\sigma\sech\frac\sigma4=\frac{18}5\,y\sech y$ and
\[
m''=-\tfrac1{25}\sech^2\tfrac\sigma5\,\tanh\tfrac\sigma5+\tfrac9{40}\sech y\,\bigl(y(1-2\sech^2y)-2\tanh y\bigr).
\]
Since $\sech^2y\le1$ and $\tanh y\le y$, the last bracket is at least $-3y$. Thus for $\sigma>0$
\[
\tfrac14m+m''\ge\bigl(\tfrac18-\tfrac1{25}\bigr)\tanh\tfrac\sigma5+\bigl(\tfrac9{10}-\tfrac{27}{40}\bigr)y\sech y>0,
\]
and $K_{h_\C}=-m''/m\le\frac14$. As $m''\to0$ and $m\to\frac12$ at infinity, $K_{h_\C}\to0$, and $K_{h_\C}$ is bounded.

\emph{The shape of $m$.} We have $m'=\frac1{10}\sech^2\frac\sigma5+\frac9{10}\sech y\,(1-y\tanh y)$, so $m'>0$ as long as $y\tanh y\le1$, and if $y\tanh y>1$, then $m'$ has the sign of
\[
\frac{\cosh y}{\cosh^2(4y/5)}-9\,(y\tanh y-1).
\]
The first term is decreasing for $y>0$, since its logarithmic derivative is $\tanh y-\frac85\tanh\frac{4y}5\le(1-\frac{32}{25})\tanh y<0$; here we used that $\tanh$ is concave on $[0,\infty)$. The function $y\tanh y$ increases to $\infty$, so $m'$ has exactly one zero $\sigma_0>0$, and $m$ is increasing on $[0,\sigma_0]$ and decreasing on $[\sigma_0,\infty)$. The derivative of $y\sech y$ is $\sech y\,(1-y\tanh y)$, so on the interval $\frac12\le y\le2$ this function has its minimum at an endpoint. Its values there are $\frac12\sech\frac12>0.44$ and $2\sech2>0.53$. Hence
\begin{equation}\label{eq:mlarge}
m>\tfrac{18}5\cdot0.44>\tfrac32\qquad\text{on }[2,8].
\end{equation}

\emph{Closed geodesics.} Let $\gamma=(\sigma(s),\vartheta(s))$ be a closed geodesic of unit speed and length $L$. By Clairaut's relation $c_0:=m(\sigma)^2|\vartheta'|$ is constant. If $c_0=0$, $\gamma$ lies on a line through $o$ and is not closed. Therefore $c_0>0$, $\vartheta$ is strictly monotone, and it changes by at least $2\pi$ along $\gamma$. Since $m|\vartheta'|\le1$, we have $m\ge c_0$ along $\gamma$, and $L\ge\int m\,|\vartheta'|\,ds\ge2\pi c_0$. If $c_0\ge\frac32$, then $L\ge3\pi$. Suppose that $c_0<\frac32$. Let $s_1\le s_2$ be the minimum and the maximum of $\sigma$ on $\gamma$. At these points $\sigma'=0$, so $m(s_1)=m(s_2)=c_0$. If $s_1=s_2$, then $\gamma$ is a parallel, so $m'(s_1)=0$ and $s_1=\sigma_0$, but $m(\sigma_0)\ge m(2)>\frac32$, a contradiction. Hence $s_1<\sigma_0<s_2$. By~\eqref{eq:mlarge} the numbers $s_1,s_2$ do not lie in $[2,8]$, and $m>c_0$ on $(s_1,s_2)$ while $m\leq c_0$ outside. Thus $s_1<2$ and $s_2>8$, and $L\ge2(s_2-s_1)>12>3\pi$.
\end{proof}

In the coordinate~\eqref{eq:confcoord}, $h_\C=e^{2u}|dz|^2$ with $u=\log m(\sigma)-\log|z|\to-\infty$ at infinity, so the bound for $u$ in Theorem~\ref{thm:point} fails. The curvature bound and the condition on closed geodesics hold with a margin. All derivatives of $m-\frac12$ are $O(\sigma e^{-\sigma/4})$ as $\sigma\to\infty$, so $h_\C$ is asymptotic, with all derivatives, to a flat cylinder of circumference $\pi$; hence all covariant derivatives of $K_{h_\C}$ are bounded, and the injectivity radius of $h_\C$ is bounded below by a positive constant.

\subsection{A translation-invariant metric on the disc}
Let $h=d\sigma^2+m(\sigma)^2dx^2$ be a complete metric on $\R^2$ with coordinates $(\sigma,x)$. The translations $\tau_a(\sigma,x)=(\sigma,x+a)$ are isometries.

\begin{proposition}\label{prop:translation}
Suppose that $h$ has a circle realization $f$ and that $f\circ\tau_a=g_a\circ f$ for all $a\in\R$, where $a\mapsto g_a$ is a continuous injective homomorphism from $\R$ to $\Isom(\HH^3)$. Put $\lambda:=m'/m$. Then one of the following holds:
\begin{enumerate}[label=(\roman*)]
\item exactly one of the integrals of $(1+\lambda^2)^{1/2}/m$ over $(-\infty,0]$ and over $[0,\infty)$ is finite;
\item $m$ is unbounded on $(-\infty,0]$ and on $[0,\infty)$.
\end{enumerate}
\end{proposition}

\begin{proof}
We may assume that $f$ is normalized. Each $g_a$ preserves $f(\R^2)$, hence $\Omega$, its ideal boundary, the plane $P$ and the half-space $H^+$. So $\{g_a\}$ is a one-parameter group of isometries of $P$. It is not elliptic, since then $g_a=\id$ for some $a\ne0$.

\emph{Parabolic case.} In the upper half-space model with the fixed point at $\infty$, the $g_a$ are the horizontal translations by $\varkappa a$ in a direction parallel to $P$, for some $\varkappa\ne0$. After a reflection and a dilation we have $\varkappa=1$. Let $\Phi$ be a primitive of $(1+\lambda^2)^{1/2}/m$. By~\cite[Proposition~14.70]{TomQ}, after replacing $\sigma$ by $-\sigma$ if necessary, there are a constant $b_1$ and an increasing diffeomorphism $\theta$ of $\R$ such that
\[
b_1+\Phi>0,\qquad e^{2\theta}=(b_1+\Phi)^2-m^{-2}.
\]
The first inequality shows that $\Phi$ is bounded below as $\sigma\to-\infty$, so the integral over $(-\infty,0]$ is finite. As $\sigma\to\infty$, $b_1+\Phi\ge e^\theta\to\infty$, so the integral over $[0,\infty)$ is infinite. This is~(i).

\emph{Hyperbolic case.} The $g_a$ are translations by $\varkappa a$, $\varkappa\ne0$, along a geodesic of $P$. Let $(\xi,y)$ be Fermi coordinates of $P$ about this geodesic, so that $g_P=d\xi^2+\cosh^2\!\xi\,dy^2$ and $g_a(\xi,y)=(\xi,y+\varkappa a)$. The support function $v$ and the foot-point map $\varphi$ satisfy $v\circ\tau_a=v$ and $\varphi\circ\tau_a=g_a\circ\varphi$; hence $v=v(\sigma)$ and $\varphi(\sigma,x)=(\xi(\sigma),\varkappa x+y_0(\sigma))$. By~\eqref{eq:foot},
\[
\sinh^2v\,\bigl(\xi'^2d\sigma^2+\cosh^2\!\xi\,(\varkappa\,dx+y_0'\,d\sigma)^2\bigr)=(1+v'^2)\,d\sigma^2+m^2dx^2 .
\]
The coefficients of $dx^2$ and of $d\sigma\,dx$ give $m=|\varkappa|\sinh v\cosh\xi$ and $y_0'=0$. The coefficient of $d\sigma^2$ gives $\sinh^2v\,\xi'^2=1+v'^2\ge1$, so
\[
\Bigl|\frac{d}{d\sigma}\arctan(\sinh\xi)\Bigr|=\frac{|\xi'|}{\cosh\xi}\ge\frac1{\sinh v\,\cosh\xi}=\frac{|\varkappa|}m .
\]
In particular $\xi'$ does not vanish, and $\arctan(\sinh\xi)$ is a monotone bounded function. Therefore $\int_{-\infty}^\infty d\sigma/m<\infty$, and $m$ is not bounded on any half-line. This is~(ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:negative}\textup{(a)}]
We construct a function $m$ with $m\ge2$ and $m''\ge-\frac14m$ that is constant on $(-\infty,0]$ and oscillates on $[0,\infty)$ between bounded values and values that grow fast. For $k\ge1$ let $N_k:=(k+1)^3\ge8$ and $\alpha_k:=\arccos(2/N_k)\in(0,\frac\pi2)$. Let $q_0:=2\pi-2\alpha_1$, $t_1:=2\pi$, and
\[
q_k:=t_k+2\alpha_k,\qquad t_{k+1}:=q_k+2\alpha_{k+1},\qquad f_k(\sigma):=N_k\cos\frac{\sigma-t_k}2\qquad(k\ge1).
\]
Let $f_0:=2$ be constant and $t_0:=0$. For $k\ge1$, on the interval $[t_k,t_{k+1}]$, whose length $2(\alpha_k+\alpha_{k+1})$ is less than $2\pi$, the function $f_k$ is decreasing and $f_{k+1}$ is increasing, and both have the value $2$ at $q_k$. On $[t_0,t_1]=[0,2\pi]$ the function $f_1$ increases from $-N_1$ to $N_1$, with value $2$ at $q_0$. With the regularized maximum~\eqref{eq:regmax} we define
\[
m:=2\ \text{ on }(-\infty,0],\qquad m:=\cM_{1/2}(f_k,f_{k+1})\ \text{ on }[t_k,t_{k+1}],\quad k\ge0 .
\]
Since $t_{k+1}-t_k\ge4\alpha_1$, this defines $m$ on $\R$. Near $0$ we have $f_1<\frac32$, so $m=2$. Near $t_k$, $k\ge1$, we have $f_k>7$ and the other function used is less than $\frac52$, so $m=f_k$ on both sides of $t_k$. Hence $m$ is smooth.

\emph{Properties of $h_*:=d\sigma^2+m(\sigma)^2dx^2$.} We have $m\ge\max(f_k,f_{k+1})\ge2$ on $[t_k,t_{k+1}]$, hence $h_*$ is complete. Since $f_k''\ge-\frac14f_k$ for all $k\ge0$, \eqref{eq:regmaxD} for functions of one variable gives
\[
m''\ge\cM_1f_k''+\cM_2f_{k+1}''\ge-\tfrac14(\cM_1f_k+\cM_2f_{k+1})\ge-\tfrac14m .
\]
Thus $K_{h_*}=-m''/m\le\frac14$. By Clairaut's relation $m^2x'$ is constant along a geodesic, so on every geodesic $x$ is strictly monotone or constant, and there are no closed geodesics.

For $k\ge1$, on $[t_k,q_k]$ we have $m\ge f_k$, and
\[
\int_{t_k}^{q_k}\frac{d\sigma}{f_k}=\frac2{N_k}\log\bigl(\sec\alpha_k+\tan\alpha_k\bigr)\le\frac{2\log N_k}{N_k},
\]
because $\sec\alpha_k=N_k/2$. The same bound, with $k+1$ in place of $k$, holds on $[q_k,t_{k+1}]$. Therefore $\int_0^\infty d\sigma/m<\infty$, whereas $\int_{-\infty}^0d\sigma/m=\infty$. The map $(\sigma,x)\mapsto(\int_0^\sigma ds/m(s),x)$ is conformal from $(\R^2,h_*)$ onto a half-plane, so $h_*$ is conformal to the disc.

\emph{There is no invariant realization.} Since $m=2$ on $(-\infty,0]$, (ii) of Proposition~\ref{prop:translation} does not hold. We show that both integrals in~(i) are infinite. With $\lambda=m'/m$ the integrand is at least $1/m$, so the integral over $(-\infty,0]$ is infinite. The integrand is also at least $|\lambda|/m=|(1/m)'|$, so the integral over $[0,\infty)$ is at least the total variation of $1/m$. For $k\ge1$ we have $m(t_k)=N_k\ge8$ and $m(q_k)\le2+\frac14$, so the variation of $1/m$ on $[t_k,q_k]$ is at least $\frac49-\frac18$, and the total variation is infinite. By Lemma~\ref{lem:symmetry}, applied to the action $\tau$ of $\R$, no circle realization of $h_*$ is unique up to congruence, and the last statement of the theorem holds.
\end{proof}

The curvature of $h_*$ is not bounded below. Where $|f_k-f_{k+1}|\le\frac12$, both functions have values in $[\frac32,\frac52]$ and slopes of absolute value at least $N_k/3$, with opposite signs. Therefore $m'$ increases by at least $2N_k/3$ over an interval of length at most $3/N_k$, on which $m\le\frac{11}4$. Hence $\inf K_{h_*}=-\infty$.
\space
\section{Open questions}\label{sec:open}

\emph{Uniqueness of the surface.} Do the metrics $h_*$ and $h_\C$ of Theorem~\ref{thm:negative} have realizations? If they do, is the image unique up to isometries of $\HH^3$? More generally, if two circle realizations, or two point realizations, of a complete metric exist, are their images congruent?

\emph{Uniqueness without decay.} Is the point realization of Theorem~\ref{thm:point} unique for every $h\in\cG_\C(\bC,\eps)$? By Corollary~\ref{cor:limit} it suffices that the difference $\psi$ of two dome functions has a limit at infinity. By the proof of Lemma~\ref{lem:bmo}, which uses only that $u$ and $|dr|_h$ are bounded, $\psi$ has bounded mean oscillation, and it solves the linear equation~\eqref{eq:comparison}, which is uniformly elliptic with bounded drift. This is not sufficient in general. The function $\psi=2\arctan(\tanh(x_1/2))$ is bounded and not constant, and it solves $\Delta\psi+\tanh(x_1)\,\partial_1\psi=0$ on $\R^2$.

The question is open even if $h$ is the lift of a metric on a torus. In this case~\cite[Theorem~11]{TomQ} gives uniqueness among surfaces that are invariant under a lattice of parabolic isometries. The dome functions of such surfaces are periodic, so the difference of two of them attains its maximum. For a second realization without this invariance the maximum need not be attained.

\emph{Metrics without uniform bounds.} For complete metrics on $\D$ or $\C$ with $K_h<1$ and closed geodesics longer than $2\pi$, one can ask which conditions at infinity are needed for existence, and for uniqueness of the map or of the surface. For the disc, the results of~\cite{TomQ} for curvature in $[-1/\eps,-\delta]$ need no bounds on derivatives. We do not know whether such bounds are needed if $-1/\eps\le K_h\le0$.
\space
\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.
\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}